\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=164mm,top=23mm,bottom=23mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}

\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.65em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Finite distance tests for smooth Whitney extension},pdfsubject={Point configurations, Markov factors and Mityagin's problem}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\hypersetup{bookmarksdepth=2}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathcal E}
\newcommand{\K}{\mathcal K}
\newcommand{\EP}{\mathrm{EP}}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Pn}{\mathcal P}
\newcommand{\vv}{\operatorname{vec}}

\newcommand{\rhoo}{\varrho}

\newcommand{\B}{\mathbb B}
\newcommand{\seq}{\mathsf s}
\newtheorem{definition}[theorem]{Definition}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)},pdftitle={Finite distance tests for smooth Whitney extension}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Finite distance tests for smooth Whitney extension\par}
\medskip
{\large Point configurations, Markov factors and Mityagin's problem\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
We characterize continuous linear extension of smooth Whitney
jets by a test on distances between finitely many points of the
closed set. At each order a single determinant inequality suffices.
The number of points can depend on the order but is uniform in
position and scale on compact sets. We give the weighted version
on arbitrary closed sets. On the line two products of distances
suffice, and the property is invariant under bi-H\"older equivalence.

A second criterion uses plurisubharmonic functions on shrinking
complex neighborhoods. It yields sharp local covering bounds on a
logarithmic scale and determines, together with a translation
argument, both growth boundaries for Markov factors. In every
real dimension the logarithms of these factors on a set with
extension are $O_\eps(n^{1+\eps})$ for every $\eps>0$. Every
positive sequence satisfying this restriction can be exceeded by
such a set. We give the other boundary for arbitrary, even
oscillating, comparison sequences. We also treat holomorphic
polynomials on plane sets.

On the line we also characterize extension of smooth restrictions
when only values are specified, and complementation of arbitrary
closed ideals. The test deletes a bounded number of factors from
a distance product. The least order of a dominating divided
difference norm is invariant under bi-H\"older changes preserving
the multiplicities. If values are given everywhere on a compact
set, adding any bounded selection of derivative orders at the
sites leaves the existence of an extension unchanged. The least
dominating order can behave differently when orders are skipped.

Mityagin's original question allows a different closed set for each
derivative. In that generality we give a separate criterion by
finite matrices of labelled points on the interval and on the line.
\end{abstract}

\medskip
\begin{center}
{\large\bfseries\color{ink}The same scales, two different answers}
\end{center}
Fix lengths $\ell_j=\exp(-2^{j+1})$ for $j=0,1,\ldots$.
Start with an interval of length $\ell_0$ and at step $j+1$
keep both end intervals of length $\ell_{j+1}$ in each
surviving interval. On the limiting Cantor set one can extend
all smooth Whitney jets by a continuous linear operator.
On the much simpler set $\{0\}\cup\{\ell_j:j\ge0\}$ one
cannot even extend the smooth restrictions by values alone
by such an operator.

What makes the difference? Look back $h$ scales from the
$j$th scale and measure depths in units of
$q_j=\log(1/\ell_j)$. In the Cantor set each step back reveals
twice as many neighboring intervals as the previous step.
On the sequence each step contributes just one site.
The two sums in the corresponding criteria are
\[
   \sum_{i=1}^h 2^{i-1}\frac{q_{j-i}}{q_j}=\frac h2,\qquad
   \sum_{i=1}^h \frac{q_{j-i}}{q_j}=1-2^{-h}.
\]
Only the first grows without bound. Theorems and proofs for
variable scales are in Sections~\ref{sec:cantor} and
\ref{sec:sequences}. Both answers can be read from products
of distances. The difficulty is to find products that work
when there is no distinguished sequence of scales.

\clearpage
\tableofcontents
\clearpage

\section{The questions and the tests}\label{sec:intro}

A smooth function on $\R^d$ has a full jet on any closed set
$A$. Every smooth Whitney jet on $A$ arises this way
\cite{Whitney}. Can one choose the function by a continuous
linear operator? We call this the \emph{extension property}
($\EP$). Equivalently, the ideal of functions flat on $A$
has a topological complement in $C^\infty(\R^d)$. A singleton
fails the test, even on the line. An interval of positive length
passes it.

We first give a test for this problem, in its usual geometric
form \cite[\S6]{Gon25}. It uses a group of points near each
anchor $a$. One can check the inequality from their mutual
distances and their distances to $a$, with no derivatives or
unknown functions. The last part of the paper addresses the extra
generality of the question as printed in
\cite[p.~124, Problem~5]{Mit}.

\subsection{A finite test in any dimension}
Use closed real balls $B(a,r)$ and put $D_j=\binom{d+j}{d}$.
Given $n\ge1$, $m\ge8n$, an anchor $a$, a radius $r$ and a
list $b_1,\dots,b_s$, form
\begin{align*}
 h_{ij}&=\tfrac12\big(|b_i-a|^2+|b_j-a|^2-|b_i-b_j|^2\big),\\
 G_k&=\left(\sum_{\nu=0}^k h_{ij}^{\,\nu}\right)_{i,j=1}^s,
 & H&=G_{2m}+r^{4m}I_s .
\end{align*}
Use the convention $h^0=1$, including for $h=0$.

\begin{theorem}[Distance test]\label{thm:distance}
A compact $A\subset\R^d$ has $\EP$ if and only if for each
$n\ge1$ there are an integer $m\ge8n$ and $r_0>0$ such that
for every $a\in A$ and $0<r<r_0$ one can find
$1\le s\le D_{2m}$ points of $A\cap B(a,r)$ satisfying
\begin{equation}\label{eq:test}
        \det(H+G_n)\ \ge\ 2^{D_n}(1-r^{2m})\det H .
\end{equation}
One may restrict the anchors to $\partial A$, the radii to
dyadic radii, or both. One may instead prescribe exactly
$D_{2m}$ slots and allow repetitions.
\end{theorem}

The two determinants have the same size. Their ratio can never
exceed $2^{D_n}$. The deficit measures how accurately the samples,
with error of order $r^{2m}$, recover the first $D_n$
coefficients of a bounded polynomial of degree at most $2m$.
The error term in $H$ permits the use of ill-conditioned
configurations and of sets on which some higher coefficients
cannot be recovered at that precision.

For an arbitrary closed $A$ the parameters in the test are
required locally uniformly in $a$. For weighted jets a single
change to the range of $r$ suffices, even at infinity
(Theorem~\ref{thm:weighted}). These are finite tests at each
anchor, order and scale. There is no bound here on the function
$n\mapsto m$, and no assertion of a finite decision procedure for
an arbitrary closed set.

\subsection{Two products on the line}
For distinct points $b_i\in A$ write
\[
 R_i=\max(t,|a-b_i|),\qquad
 L_i=\prod_{j\ne i}|b_i-b_j| .
\]
Empty products are one.

\begin{theorem}[Product test]\label{thm:product}
A compact $A\subset\R$ has $\EP$ if and only if for every
integer $p\ge1$ there are $N$ and $t_0>0$ such that for
$a\in A$ and $0<t<t_0$ one can choose $1\le s\le N$
distinct points of $A$ with
\begin{equation}\label{eq:products}
                  \prod_i R_i\le t^p,\qquad
                  L_i\ge t^p\quad(1\le i\le s).
\end{equation}
The following modifications preserve the equivalence.
\begin{enumerate}
\item One may also require $L_i\ge\prod_{j\ne i} R_j$ and that
all the points lie in $B(a,t^{c_p})$ for some $c_p>0$.
\item One may weaken the second inequality in
\eqref{eq:products} to $L_i\ge t^{Bp}$ for some fixed
$B\ge1$ independent of $p$.
\end{enumerate}
\end{theorem}

The first product calls for many points near $a$. The second
limits the cost of using points near one another. In particular
$\EP$ is invariant under bi-H\"older equivalence between compact
subsets of the line. In the plane an arbitrarily small shear of
any prescribed finite smoothness can change the answer
(Section~\ref{sec:metric}). The planar statement concerns all
real jets, including derivatives transverse to a graph.

\subsection{Growth of Markov factors}
Let $A\subset\R^d$ be nonempty and compact. Write
\begin{equation}\label{eq:markov}
 M_n(A)=\sup\big\{\|\nabla P\|_A:
 P\in\Pn_n(\R^d),\ \|P\|_A\le1\big\},
\end{equation}
where $\Pn_n$ consists of real polynomials of total degree at
most $n$ and the norms are suprema, using Euclidean length
for the gradient. On the line complex coefficients give the
same answer by taking a rotated real part at the point of
differentiation. We use $n\ge1$ and write $V\prec U$ for
$V_n/U_n\to0$.

Alpan and Goncharov \cite[Problem~4]{AG} ask for the boundaries
of the range in which growth of Markov factors leaves $\EP$
undecided. We use the two comparisons specified in
\cite[p.~56]{Gon25}. A sequence is on the fast side if
$U\prec M(A)$ forces failure of $\EP$, and on the slow side if
$M(A)\prec U$ forces $\EP$. The following formulation describes
the failures of these implications and gives examples whenever
one can exist.

\begin{theorem}[Both growth boundaries]\label{thm:growth}
Fix $d\ge1$. For an arbitrary positive sequence $U$ put
$b_n=\inf_{k\ge n}U_k/k^2$.
\begin{enumerate}
\item There exists a compact $A\subset\R^d$ with $\EP$ and
$U\prec M(A)$ if and only if
\begin{equation}\label{eq:fast}
        \log^+U_n=O_\eps(n^{1+\eps})\quad\text{for every }\eps>0.
\end{equation}
\item There exists a compact $A\subset\R^d$ without $\EP$
and with $M(A)\prec U$ if and only if $b_n$ has no polynomial
upper bound.
\end{enumerate}
Both equivalences remain valid if the little-oh comparisons in
the existence statements are replaced by big-oh comparisons.
\end{theorem}

For example, some set with $\EP$ beats $\exp(n\log^2 n)$ for
all large $n$. This contradicts the proposed exponential upper
boundary in \cite[p.~56]{Gon25}. On the other side, when
$U_n/n^2$ is nondecreasing, the slow side consists exactly of
the polynomially bounded sequences. For general sequences the
tail infimum matters. A sequence can be enormous at most
indices and still force extension. The two implications need
not be mutually exclusive. For $U_n=n^2$ at even indices and
$U_n=\exp(n^2)$ at odd indices, $b_n=1$ and
\eqref{eq:fast} fails, so both implications hold.

Two different arguments give the upper estimate in
\eqref{eq:fast}. A complex variable argument in
Sections~\ref{sec:psh}--\ref{sec:tubes} works in every
dimension. On the line a metric argument
(Section~\ref{sec:elementary}) uses only the two products.
Section~\ref{sec:complex} gives the different boundaries
obtained when testing real planar extension by the smaller
class of polynomials in $z$ alone.

\subsection{How the problems fit together}
For a common closed set, the functional-analytic starting point
is the dominating norm criterion of Tidten \cite{Tid}, with
its weighted analogue due to Debrouwere and Van Boxstael
\cite{DVB}. We use a power of the input and two cutoffs to
extract local information from values alone. This reduces
the geometry to finite-dimensional linear algebra. A second
use of the same argument, combined with the point extension
theorem behind Demailly's approximation of plurisubharmonic
functions, gives estimates at many scales.

There is an intermediate problem on the line. We can require
values only, or prescribe an initial segment of the derivatives
at each point, possibly of different lengths. This includes all
closed ideals by Whitney's spectral theorem. The role of a
fixed number of deletions from a product of distances is
explained in Sections~\ref{sec:ideals}--\ref{sec:clouds}.
The test in Theorem~\ref{thm:trim} decides the existence of a
continuous linear extension, including for sets with isolated
points. The proof uses the theorem on closed ideals of Frerick,
Jord\'a and Wengenroth \cite{FJW}.

A further simplification is possible even outside the class
of ideals. Suppose values are given throughout a compact
$K\subset\R$ and at each site some derivatives are prescribed
as well, with arbitrary gaps between orders. There is a
continuous linear extension exactly when
\begin{enumerate}
\item values on $K$ alone admit such an extension, and
\item the orders prescribed at isolated points are bounded.
\end{enumerate}
This is Corollary~\ref{cor:skipclosed}, which also treats
unbounded closed $K$. The proof moves some of the roots of a
test polynomial to one center. In the other direction a rapid
decay estimate decomposes the extra equations into independent
finite problems. We obtain the least dominating order of the
quotient norms from these finite problems. In contrast with
the case of initial segments, the order can change under a
bi-Lipschitz $C^1$ map carrying the same derivative labels
(Example~\ref{ex:skips}).

The original question permits different sets $F_j$ on which
the $j$th derivative must vanish. That kernel need not be an
ideal. In Section~\ref{sec:labels} we give a point-matrix test
with a different quantifier structure. The proof reconstructs
one projection from all finite tests. The common-set and
labelled criteria can be read separately.

\section{Local estimates and weights}\label{sec:analytic}

\subsection{The input from extension theory}
For a closed $A\subset\R^d$ write $F=(F^\alpha)_\alpha$ for a
smooth Whitney jet, and set
\[
 T_a^j F(x)=\sum_{|\alpha|\le j}
      F^\alpha(a)\frac{(x-a)^\alpha}{\alpha!}.
\]
Each component is continuous, and, for $|\alpha|\le j$,
\[
 R_{j,\alpha}(x,y)=F^\alpha(x)-\partial^\alpha T_y^jF(x)
       =o(|x-y|^{j-|\alpha|})
\]
locally uniformly on $A$ as $|x-y|\to0$. On a compact set
use the seminorm
\[
 p_j(F)=\max_{|\alpha|\le j}\sup_A|F^\alpha|
       +\max_{|\alpha|\le j}\sup_{\substack{x,y\in A\\0<|x-y|\le1}}
          \frac{|R_{j,\alpha}(x,y)|}{|x-y|^{j-|\alpha|}} .
\]
An empty supremum of nonnegative quantities is zero. On general
closed sets the ordinary space $\E(A)$ uses these seminorms on
compact subsets. The jet map is denoted by $j_A$. We take
$\EP$ to mean that $j_A:C^\infty(\R^d)\to\E(A)$ has a
continuous linear right inverse. The equivalence with
complementability follows from surjectivity and the open mapping
theorem.

We also treat the spaces of \cite{DVB}. Let $w\ge0$ on $\R^d$
satisfy, with $A_0,D_0>1$,
\begin{equation}\label{eq:w}
  w(y)\le A_0 w(x)+\log D_0\quad (|x-y|\le1).
\end{equation}
In both terms of $p_j$ multiply the quantity at $x$ by
$e^{Mw(x)}$, and take the suprema over all of $A$. Denote
the result by $p_{M,j}$, and write $\K_w(A)$ for jets for which
all these quantities are finite. Use all $M\ge0$ and $j\ge0$.
On $\R^d$ the function seminorms are
\[
      \|f\|_{M,j}=\max_{|\alpha|\le j}\sup_x
             e^{Mw(x)}|\partial^\alpha f(x)|.
\]
Let $\EP_w$ denote the corresponding right inverse property.
For compact $A$ this is equivalent to $\EP$, by multiplication
of the output by a fixed cutoff. For general $A$, the case $w=0$
requires bounded derivatives of every order and is different
from the ordinary local problem.

We use the following precise consequence of
\cite[Theorems 5.3 and 5.6]{DVB}. A sufficient condition for
$\EP_w$ is that there be one $\gamma\in(0,1)$ such that for
every $n$ and $M$ there are $j\ge n$, $K\ge M$ and $C$ with
\begin{equation}\label{eq:input}
 \max_{|\alpha|\le n}\sup_{a\in\partial A}
   e^{Mw(a)}|F^\alpha(a)|
       \le C\|F^0\|_A^\gamma\,p_{K,j}(F)^{1-\gamma}.
\end{equation}
Indeed $p_{0,0}\ge\|F^0\|_A$, and the exponent of the high
seminorm in that theorem is $1-\gamma$. The cited result concerns
proper closed sets. For $A=\R^d$ the assertion is immediate,
as it is for the empty set. For compact sets one can also use
the classical dominating norm criterion \cite{Tid}. The role of
the exponent being independent of the order is essential here.
We allow the loss $j-n$ to be arbitrary. See
\cite{Fre,FJJW} for the context of polynomial estimates and
controlled losses.

\begin{theorem}[Closed sets]\label{thm:weighted}
For any closed $A$, $\EP_w$ is equivalent to the distance test
of Theorem~\ref{thm:distance} with
\begin{equation}\label{eq:window}
                         0<r<r_0 e^{-w(a)}.
\end{equation}
For ordinary $\EP$ on any closed set one uses $0<r<r_0$ and
lets $m,r_0$ depend also on an arbitrary compact set in which the
anchors are required to lie. The variants concerning boundary,
radii and list size apply in each case.
\end{theorem}

\subsection{A sufficient polynomial estimate}
Write $|Q|_a$ for the largest absolute coefficient in the
expansion of $Q(a+x)$ in monomials $x^\alpha$. All fixed-degree
changes of coefficient norm below are uniform in $a$.

\begin{lemma}\label{lem:box}
Suppose that for a fixed $\gamma\in(0,1)$ and every $n\ge1$
there are $l\ge n$, $C,r_0>0$ such that for all $a\in\partial A$
and dyadic $r$ in \eqref{eq:window}, every $Q\in\Pn_l$ satisfies
\begin{equation}\label{eq:box}
 |Q|_a\le1,\quad \|Q\|_{A\cap B(a,r)}\le r^l
 \quad\Longrightarrow\quad
 \max_{|\alpha|\le n}|\partial^\alpha Q(a)|\le C r^{\gamma l}.
\end{equation}
Then $A$ has $\EP_w$.
\end{lemma}

\begin{proof}
Shrink $r_0$ to be at most $1/2$. Fix the desired $M,n$, and
put $v=\|F^0\|_A$. For any $L>0$ we may choose $K\ge M$ so
that, with $Q=T_a^lF$ and
$H=C_0 e^{-L w(a)}p_{K,l}(F)$,
\[
 |Q|_a\le H,\qquad
 |F^0(x)-Q(x)|\le H |x-a|^l
                \quad(x\in A\cap B(a,1)).
\]
This follows from \eqref{eq:w} with $x,a$ interchanged, using
the weight at $x$ in the remainder. If $H=0$ there is nothing
to show. When $v=0$, apply \eqref{eq:box} to $Q/H$ at
arbitrarily small dyadic radii. Otherwise let
$\rhoo=(v/H)^{1/l}$. If $2\rhoo< r_0 e^{-w(a)}$, choose a dyadic
$r\in[\rhoo,2\rhoo)$ and apply the estimate to $Q/(2H)$.
This gives $C' v^\gamma H^{1-\gamma}$ for the low derivatives
of $Q$ at $a$. In the other case the trivial bound $C_l H$
is at most
\[
           C'' e^{\gamma l w(a)}v^\gamma H^{1-\gamma}.
\]
Choose $(1-\gamma)L\ge M+\gamma l$ and apply \eqref{eq:input}.
\end{proof}

\begin{remark}\label{rem:compactDN}
For later use on a compact set, a direct estimate
$\max_{|\alpha|\le n}\|F^\alpha\|_A
\lesssim \|F^0\|_A^\gamma p_j(F)^{1-\gamma}$
for all $n$ also gives the full dominating norm condition.
Indeed normalize a high seminorm to one, using the derivative
estimate at order $2n$ and including order $2n+1$ in the
normalization. Put $u=\|F^0\|_A^\gamma\le1$. For pairs at
distance at least $u^{1/(2n)}$, the normalized remainder of
order $n\ge1$ is $O(u^{1/2})$ by the low derivative bound.
For closer pairs expand to order $2n$ and use the same bound
on the added terms. The remaining error divided by
$|x-y|^{n-|\alpha|}$ is $O(|x-y|^n)$. This proves the assertion,
including $u=0$ by passage to the limit. As usual a fixed
finite family of lower seminorms can be absorbed into a higher
one by Taylor expansion.
\end{remark}

\section{Reading a small ball from values}\label{sec:read}

Here and below $\B(a,R)$ denotes an open ball in $\C^d$.
We regard $\R^d$ as its real slice. We use Euclidean norms,
with constants allowed to depend on the dimension and the fixed
orders. We write $X\lesssim Y$ for $X\le C Y$, specifying
uniformity when needed.

\begin{lemma}[Local reading]\label{lem:read}
Suppose $A$ has $\EP_w$. Given an integer $p\ge1$, there
are $k>1$, $L,C>0$ such that for $a\in A$,
$s\ge L(1+w(a))$, $\tau=e^{-s}$, $R=\tau^{1/k}$ and
$f$ holomorphic and bounded in $\B(a,R)$,
\begin{equation}\label{eq:read}
 \|f\|_{\B(a,\tau)}
   \le C\left(\|f\|_{A\cap\B(a,R)}
       +\tau^p\|f\|_{\B(a,R)}\right).
\end{equation}
Under ordinary $\EP$ the same holds with $s\ge L$, uniformly
for anchors in an arbitrary fixed compact set.
\end{lemma}

\begin{proof}
Write $Tg$ for the chosen extension of $j_A g$. On smooth inputs
supported in $B(a,1)$ we have for every $q$
\begin{equation}\label{eq:Tbound}
    \|Tg\|_{C^q(B(a,1))}
      \le C_q e^{H_q w(a)}\|g\|_{C^{h_q}(\R^d)}.
\end{equation}
In fact $T$ is continuous on the ambient function space, and
\eqref{eq:w} bounds its finitely many input weights on the
support. In the ordinary case take the output on a compact
neighborhood of all the unit balls and omit the exponential.
In both cases $Tg$ agrees to infinite order with $g$ on $A$
and only depends on its jet there.

We first establish a real-variable estimate for an integer $b\ge1$.
There is a finite $h$ such that, for smooth real $g$ supported
in $B(a,1)$,
\begin{equation}\label{eq:real}
  \|g\|_{C^h}\le1,\quad \|g\|_A\le\tau^b
          \quad\Longrightarrow\quad
  \|g\|_{B(a,\tau)}\lesssim\tau^b.
\end{equation}
We may increase $L$ after all orders have been chosen. Put
$l=h_0$, take an integer $J>4(bl+1)$, set $\beta=1/2$
and choose an integer $q$ with $\beta q\ge bJ+1$.
Take $h\ge\max(h_q,l,q,2b)$, and make
$e^{H_i w(a)}\le\tau^{-1}$ for $i=0,q$.

Apply the zero-order bound to
$\tau^{bJ}\chi(g/\tau^b)$, where $\chi$ is smooth and compactly
supported on $\R$ and equals $u^J$ near $[-1,1]$.
The input agrees with $g^J$ near $A$. Its $C^l$ norm is
$O(\tau^{b(J-l)})$ by the chain rule. Apply the order $q$
bound to $g^J$ itself. This gives both bounds on the same output.
\[
 \|T(g^J)\|_{B(a,1)}\lesssim \tau^{b(J-l)-1},\qquad
 \|T(g^J)\|_{C^q(B(a,1))}\lesssim\tau^{-1}.
\]
Taylor's formula at $a$, where $g^J-T(g^J)$ is flat,
now gives
\[
        \|g^J\|_{B(a,\tau^\beta)}
         \lesssim \tau^{b(J-l)-1}+\tau^{\beta q-1}.
\]
Hence $|g|\lesssim\tau^{b-1/4}$ there. The Taylor polynomial of
$g$ of degree $2b-1$ has the same bound there, since the
remainder is $O(\tau^{2b\beta})=O(\tau^b)$. Equivalence of norms on polynomials
of fixed degree on a unit ball, after rescaling, yields
\[
 |\partial^\alpha g(a)|\lesssim
       \tau^{b-1/4-\beta|\alpha|}\quad (1\le|\alpha|< b).
\]
At radius $\tau$ the exponent for each such term is
$b-1/4+|\alpha|/2\ge b+1/4$. There are no such terms if $b=1$.
Since $a\in A$, the constant term is bounded by $\tau^b$.
The remainder after degree $b-1$ completes \eqref{eq:real}.

Apply \eqref{eq:real} with $b=p+1$. By homogeneity it suffices
to prove \eqref{eq:read} under $\|f\|_{\B(a,R)}\le1$ and
$\|f\|_{A\cap\B(a,R)}\le\tau^p$, by division by the larger
of the two corresponding ratios. Multiply the real and imaginary
parts on $\R^d$ by a cutoff supported in $B(a,R/2)$ and equal
to one on $B(a,R/4)$, obtained by dilation of a fixed function.
The $C^h$ costs are at most $C_h R^{-h}$ by Cauchy's estimates.
Take $k\ge\max(h,p+1,2)$ and multiply each input by
$\tau/\max(1,C_h)$. The hypotheses of \eqref{eq:real} hold,
so on the real ball of radius $\tau$ we obtain
$|f|\lesssim\tau^p$. On the complex ball of this radius the
remainder after degree $p$ is $O((\tau/R)^{p+1})=O(\tau^p)$.
The fixed-degree polynomial bound on the real unit ball
controls the norm on the complex unit ball, proving the claim.
\end{proof}

\begin{corollary}\label{cor:slack}
Under the hypotheses of Lemma~\ref{lem:read}, for each $n\ge1$
and every sufficiently large $m$ the implication
\eqref{eq:box} holds with $l=2m$, $\gamma=7/8$,
all anchors and all sufficiently small radii as in
\eqref{eq:window}. In the ordinary case the assertion is
uniform on each compact set of anchors with $0<r<r_0$.
\end{corollary}

\begin{proof}
Take $p=8n$, $\tau=r^{m/(4n)}$, so $\tau^p=r^{2m}$.
Choose $m$ large enough that $\tau^{1/k}\le r$ and
$-\log\tau\ge L(1+w(a))$ whenever $r<e^{-1-w(a)}$.
A polynomial in the hypothesis has bounded norm on the complex
unit ball about $a$ with a bound depending on $m,d$.
By \eqref{eq:read} it is $O(r^{2m})$ on the complex ball of
radius $\tau$. Cauchy's estimates up to order $n$ cost at most
a constant times $\tau^{-n}=r^{-m/4}$.
\end{proof}

Only the bounds \eqref{eq:Tbound}, matching jets and dependence
on the restricted jet were used. For instance a continuous,
positively homogeneous right inverse gives these same bounds
by continuity at zero and rescaling. Thus its existence already
implies the existence of a continuous linear one by the tests below.

\section{The two determinants}\label{sec:matrix}

We prove Theorems~\ref{thm:distance} and \ref{thm:weighted}.
No unisolvence assumption on the sample points will be needed.
Put
\[
 v_l(x)=\left(\sqrt{\frac{|\alpha|!}{\alpha!}}x^\alpha
                    \right)_{|\alpha|\le l}
       \in\R^{D_l}.
\]
Thus $v_l(x)\cdot v_l(y)=\sum_{j=0}^l(x\cdot y)^j$.
Use these weighted monomials in this section. Being fixed for each
$l$, the change of coefficient norm affects only constants.

\subsection{An error formula}
Let $X$ be any real $s$ by $D$ matrix, $U$ a $D$ by $b$ matrix
with orthonormal columns, and $\rho>0$. Put
\[
 H=XX^*+\rho^2 I,\quad
 V=I+\rho^{-2}X^*X,\quad
 R=U^*V^{-1}U,\quad
 \Delta=1-\frac{\det(H+XUU^*X^*)}{2^b\det H}.
\]
Then
\begin{equation}\label{eq:res}
  0\le R\le I,\qquad
  1-\Delta=\det(I-R/2),\qquad
  \Delta\le\tfrac12\tr R\le b\Delta .
\end{equation}
Indeed, $X^*H^{-1}X=I-V^{-1}$ by multiplication by $V$,
and $\det(I+YZ)=\det(I+ZY)$ gives the determinant formula.
For $0\le z_i\le1$, the loss $1-\prod_i(1-z_i)$ lies between
$\max_i z_i$ and $\sum_i z_i$. Apply this to half the
eigenvalues of $R$.

The diagonal entries have the variational description
\begin{equation}\label{eq:coord}
 R_{ii}=\sup_{c\ne0}
 \frac{|(U^*c)_i|^2}{|c|_2^2+\rho^{-2}|Xc|_2^2}.
\end{equation}
Cauchy--Schwarz in the $V$ inner product proves this, with
equality for $c=V^{-1}Ue_i$. In particular
\[
           |U^*c|_2^2\le 2b\Delta
                   (|c|_2^2+\rho^{-2}|Xc|_2^2).
\]

\subsection{Keeping only actual samples}
Take $D=D_l$, $b=D_n$ with $l\ge n$, and take $U$ to be
inclusion of the first $b$ coordinates. For a nonempty compact
$E\subset B(a,1)$ choose $D$ rows of largest absolute determinant
from
\begin{equation}\label{eq:rows}
       \{v_l(x-a):x\in E\}\ \cup\ \{\rho e_i:1\le i\le D\}.
\end{equation}
The maximum is positive since the coordinate rows alone give
$\rho^D$. Every row in \eqref{eq:rows} is a combination of the
selected rows with coefficients of absolute value at most one,
by replacing a row and using Cramer's rule. Keep the actual
samples, completing the list to $D$ by arbitrary actual samples
from $E$ if desired. If the selected rows were all coordinate
rows, include at least one actual sample. Let $X$ have the
resulting sample rows. For $V$ as above we get
\begin{equation}\label{eq:rowscost}
  \sup_{x\in E}|v_l(x-a)\cdot c|\le
                      D\rho (c^*Vc)^{1/2}.
\end{equation}
Each original coordinate row is controlled by the first part
of the cost, each retained sample by the second. The auxiliary
rows play no role in the two sample determinants.

\begin{proof}[Proof of the distance test, necessity]
Let $l=2m$ as in Corollary~\ref{cor:slack},
$\rho=r^{2m}$ and $E=A\cap B(a,r)$. We may use compactness of
this last set also when $A$ is unbounded. Apply
\eqref{eq:rowscost} and the corollary after dividing the
polynomial with coefficient vector $c\ne0$ by a fixed multiple
of $(c^*Vc)^{1/2}$. Each low coordinate is bounded by
$C r^{7m/4}(c^*Vc)^{1/2}$. By \eqref{eq:coord} and
\eqref{eq:res}, $\Delta\lesssim r^{7m/2}\le r^{2m}/C'$
for arbitrarily large fixed $C'$ on decreasing $r_0$.
Now $XX^*=G_{2m}$ and $XUU^*X^*=G_n$ by polarization.
This proves \eqref{eq:test} with either convention on list size.
\end{proof}

\begin{proof}[Proof of sufficiency in the weighted and compact cases]
Under \eqref{eq:test}, $\Delta\le r^{2m}$. Each polynomial
in the hypotheses of Lemma~\ref{lem:box} with $l=2m$
has $|c|_2^2+\rho^{-2}|Xc|_2^2\le C_{d,m}$, since there
are at most $D_{2m}$ rows. Thus the low coefficients are
$O(r^m)$. This proves \eqref{eq:box} with $\gamma=1/2$.
The lemma applies even with the stated restrictions on anchors
and radii.
\end{proof}

\subsection{Ordinary closed sets}
Let the test hold uniformly on compact sets of boundary anchors.
For $R\ge2$ form
\[
       K_R=(A\cap B(0,R))\cup\{x:R\le |x|\le 2R\}.
\]
Below radius $R$ a boundary anchor belongs to $\partial A$
and all its samples at distance less than one remain available
in $K_R$. For the other anchors a ball of radius $r/4$
in $K_R\cap B(a,r)$ is available for all small $r$. Such a ball
gives \eqref{eq:box} for the same $l=2m$ and $\gamma=1/2$.
Indeed after scaling about $a$ by $r$ one controls a polynomial
on a ball of radius $1/4$ with bounded center, hence also its
coefficients at the origin. The loss on scaling back is at most
$r^{-n}$. Thus $K_R$ has $\EP$.

Use a locally finite smooth partition of unity with compact
supports to split a jet on $A$. For each piece take $R$ with
the support strictly inside the inner ball, and assign zero
jets to the annulus. This is continuous into $\E(K_R)$, by
the positive margin and the product rule. Extend, then multiply
by a cutoff equal to one near the support and still inside the
inner ball. Take the cutoffs with locally finite supports, for
instance by using a partition on successive annuli of bounded
width. The sum is a continuous linear extension. This finishes
Theorem~\ref{thm:weighted}.

\begin{corollary}[Interior balls]\label{cor:balls}
Suppose that near each boundary anchor of a compact $A$, the
set $A\cap B(a,r)$ contains a real ball of radius $c r^H$,
uniformly for all small $r$, for fixed $c>0$, $H\ge1$.
Then $A$ has $\EP$.
\end{corollary}
\begin{proof}
Take $l=\lceil4Hn\rceil$ in \eqref{eq:box}. At the center
$y$ of the included ball the hypothesis on $Q$ gives
$|\partial^\beta Q(y)|\lesssim r^{l-H|\beta|}$ by scaling
on this ball. Use this estimate only through order $2n$.
For higher orders use the a priori coefficient bound.
Translating back to $a$ costs no negative powers for the low
terms, and the higher terms carry a factor $r^{n+1}$
for every derivative of order at most $n$. Consequently the
low derivatives are $O(r^n)$ and one can take
$\gamma=1/(4H+1)$ uniformly in $n$. This proves the familiar
sufficient condition of \cite[p.~124]{Fre}.
\end{proof}

\section{Extremal configurations on the line}\label{sec:line}

\subsection{The same threshold in both products}
Fix $p$ and $t$ in Theorem~\ref{thm:product}, and set
$\tau=\sqrt{t}$. Apply Lemma~\ref{lem:read} with order $2p$
at radius $\tau$, and let $E=A\cap B(a,\tau^{1/k})$.
For a finite set $S\subset E$ consider
\begin{equation}\label{eq:ext}
            t^{-p|S|}\prod_{\{x,y\}\subset S,\ x\ne y}|x-y|.
\end{equation}
Here each unordered pair occurs once. For fixed small $t$ the
maximum is attained, since $\diam E\le 2\tau^{1/k}<1$ gives
quadratic decay in the logarithm as the cardinality increases.
For each size use compactness and give repeated tuples score
zero. A singleton beats the empty set. Label a maximal set
$b_1,\ldots,b_s$ and write
\[
    W(z)=\prod_{j=1}^s(z-b_j),\qquad
    W_i(z)=\prod_{j\ne i}(z-b_j).
\]
Adding a point, deleting a point and replacing a point give,
respectively,
\begin{equation}\label{eq:operations}
     \|W\|_E\le t^p,\qquad L_i\ge t^p,\qquad
     \|W_i\|_E\le L_i.
\end{equation}
In particular $t^p\le(2\tau^{1/k})^{s-1}$ implies
$s\le1+4kp$ for all sufficiently small $t$.
The polynomials are uniformly bounded on the complex disk of
radius $\tau^{1/k}$ about $a$ and Lemma~\ref{lem:read} gives
\[
           |W(a+\mathrm i\tau)|\le C t^p,\qquad
           |W_i(a+\mathrm i\tau)|\le C L_i.
\]
The estimate on the circle follows by continuity.

There is no need to carry $C$ into the product criterion.
For either polynomial use the corresponding set of roots $S'$.
If every root has distance at least $t$ from $a$, the product
of the truncated distances is its absolute value at $a$, already
controlled by \eqref{eq:operations}. Otherwise for at least one
root the factor $t$ is at most $t/\tau$ times the modulus of the
corresponding factor at $a+\mathrm i\tau$. All other factors
are at most their moduli there. Now $C t/\tau\le1$ for small
$t$. This proves the strongest necessity in
Theorem~\ref{thm:product}, with $c_p=1/(2k)$.

\subsection{Interpolation with a fixed loss in the exponent}
We prove sufficiency even with the weaker lower bound $t^{Bp}$.
For $n\ge1$ take $p\ge2n$, set $h=\max(N,p+1)$, and take any
smooth real $f$ with $C^h$ norm at most one on a fixed interval
containing $A+[-1,1]$. Assume that
$\|f\|_A\le t^{(B+1)p}$. Interpolate at the given $s$ nodes.
On $[a-t,a+t]$ the Lagrange remainder has modulus at most
\[
               \frac{2^s}{s!}\prod_i R_i\le C_N t^p.
\]
This uses the ordinary real-variable remainder, including the
case of evaluation outside the convex hull of the nodes.
Each term of the interpolant is bounded by
$C_{A,N}t^{(B+1)p}/L_i\le C_{A,N}t^p$.
Consequently $\|f\|_{[a-t,a+t]}\lesssim t^p$.
Taylor approximation at $a$ through degree $p-1$, followed
by rescaling, gives
\begin{equation}\label{eq:derivline}
       |f^{(j)}(a)|\lesssim t^{p-j}\qquad(0\le j\le n).
\end{equation}

For each jet $F$ the open mapping theorem applied to $j_A$
bounds the infimum of the required $C^h$ norms of representatives
by $C p_l(F)$ for some $l$. For any positive upper bound $H$
strictly above this infimum use $f/H$ for a representative of
norm at most $H$ and take $t=(\|F^0\|_A/H)^{1/((B+1)p)}$.
For $t\ge t_0$ use the trivial bound, and for $\|F^0\|_A=0$
let $t$ tend to zero in \eqref{eq:derivline}. We obtain
\eqref{eq:input} for $w=0$ with the fixed exponent
$\gamma=1/(2(B+1))$, proving Theorem~\ref{thm:product}.

\begin{remark}\label{rem:alternatives}
One can replace the lower bound on $L_i$ entirely by
$\prod_{j\ne i}R_j\le C_p L_i$. Indeed this bounds each
Lagrange basis function on $[a-t,a+t]$ by $2^{s-1}C_p$.
One can also omit the cardinality bound from the version with
$L_i\ge t^{Bp}$ if all nodes are required to lie within
$t^{c_p}$ of $a$. The deletion estimate above then bounds
the size. Without either restriction a distant interval could
supply arbitrarily many nodes.
\end{remark}

\begin{corollary}[Weighted product test]\label{cor:wline}
For a closed $A\subset\R$ the product test, with the nodes
restricted to $[a-1/4,a+1/4]$ and
$0<t<\exp(-L_p(1+w(a)))$, characterizes $\EP_w$.
Both modifications in Theorem~\ref{thm:product} are valid.
\end{corollary}
\begin{proof}
Necessity follows from the same extremal argument. For the
converse use the weighted surjectivity theorem of \cite{DVB}
and the open mapping theorem. For any prescribed $S$ one may
take the upper bound for the local $C^h$ norm on
$[a-1/2,a+1/2]$ to be
$H=C e^{-S w(a)}p_{K,l}(F)$ with $K,l$ sufficiently large.
Indeed use the function seminorm with weight index $A_0 S$
and \eqref{eq:w}. On this interval repeat the interpolation
argument, taking $t_0=\exp(-L_p(1+w(a)))$ and increasing $L_p$
if needed. In the case $t\ge t_0$ one pays the additional factor
$\exp(\gamma (B+1)p L_p(1+w(a)))$ in the estimate by
$H^{1-\gamma}\|F^0\|_A^\gamma$. Increasing $S$ absorbs this
factor and the desired output weight simultaneously.
\end{proof}

\begin{corollary}[Bi-H\"older invariance]\label{cor:holder}
Homeomorphic compact subsets of the real line have the same
extension property if the homeomorphism and its inverse are
H\"older continuous.
\end{corollary}
\begin{proof}
Suppose $A$ has $\EP$ and
$c|x-y|^\beta\le |f(x)-f(y)|\le C|x-y|^\alpha$ on $A$
with $0<\alpha\le1\le\beta$.
For a target scale $t$ use $u=t^{1/\alpha}$ in the source
test of order $2p$. The first product on the image is at most
$\max(C,1)^N u^{2\alpha p}\le t^p$ for small $t$.
Each second product is at least
$\min(c,1)^N u^{2\beta p}\ge t^{(2\beta/\alpha+1)p}$.
The exponent loss is uniform in $p$, even though the necessary
smallness of $t$ depends on $p$. Apply the weak test and then
argue in the reverse direction.
\end{proof}

\section{A finite-smoothness change of coordinates}\label{sec:metric}

A $C^\infty$ diffeomorphism preserves $\EP$, by composition on
functions and transport of jets. The next example gives a sharp
distinction between this fact and Corollary~\ref{cor:holder}.

\begin{theorem}\label{thm:shear}
For every integer $k\ge0$ there is a shear of $\R^2$, arbitrarily
close to the identity in $C^{k,1}$, which carries a compact set
without $\EP$ to one with $\EP$. One can take the original set
to be a line segment, or the closure of a bounded domain.
\end{theorem}

\begin{proof}
Put $l=k+1$ and extend $g_0(x)=x^l(1-x)^{l+1}$ on $[0,1]$
periodically. Define
\[
       g(x)=\sum_{j\ge0} 2^{-(l+1)j}g_0(2^j x).
\]
The terms have summable $C^{l-1,1}$ norms. At every dyadic
rational the two one-sided derivatives of order $l$ differ.
In fact the jump from left to right for $g_0$ at an integer
is $l!$, and every summand having a jump there contributes
$2^{-j}l!$. Passage to one-sided limits of difference quotients
of order $l-1$ is justified by the summable Lipschitz bounds.
Thus $g$ is smooth on no open interval.

The graph $G$ on $[0,1]$ is a uniqueness set for polynomials.
Otherwise choose a nonzero relation of least degree in the second
variable. That degree is positive, and minimality implies that
the derivative in the second variable is nonzero at some interior
point of the graph. The implicit function theorem would give
a smooth interval. In particular for each fixed degree the
coefficient norm of a polynomial is bounded by a constant times
its supremum on $G$.

Fix $\xi>0$ as small as desired and use
$\Phi(x,y)=(x,y+\xi g(x))$. The inverse is the opposite shear.
For a dyadic interval $[x_0,x_0+s]$ of length $s=2^{-j}$
in $[0,1]$, the exact identity
\begin{equation}\label{eq:selfgraph}
      g(x_0+su)=Q(u)+s^{l+1}g(u),\qquad 0\le u\le1,
\end{equation}
has $\deg Q\le 2l+1$ and uniformly bounded coefficients.
Indeed each of the first $j$ summands is a polynomial there,
their sum is uniformly bounded, and the tail is a rescaled copy.

Consider an anchor $(x,\xi g(x)+h)$ with $x\in[0,1]$ and
$0\le h\le r^{l+1}$. Take a dyadic interval containing $x$
with $s\asymp r$, small enough that the graph piece in
\eqref{eq:selfgraph}, with vertical factor $\xi$, is in the
$r$-ball about the anchor. For small $r$ this is possible by
the Lipschitz bound, also at endpoints. Suppose a polynomial
$P$ of degree $b$ has modulus at most $r^b$ on this piece.
The pullback by
\[
   (u,v)\longmapsto
         (x_0+su,\ \xi Q(u)+\xi s^{l+1}v)
\]
has degree at most $(2l+1)b$ and coefficient norm
$O_{b,\xi}(r^b)$ by uniqueness on $G$. The inverse image of
the anchor stays bounded, including its second coordinate by
$h\le r^{l+1}$. Each derivative of order $j\ge1$ of the inverse
there is $O_{j,\xi}(s^{-(l+1)-j})$. The chain rule therefore
bounds derivatives of $P$ through order $n$ at the anchor by
\begin{equation}\label{eq:graphcost}
                  C_{b,n,\xi}r^{b-(l+2)n}.
\end{equation}
Taking $b\ge2(l+2)n$ proves \eqref{eq:box} for the sheared
segment. The original segment fails Corollary~\ref{cor:slack}
by the polynomial $y$.

For a domain take
\[
 K=\{(x,y):0\le x\le1,\ 0\le y\le f(x)\},\qquad
 f(x)=e^{-1/x}\ (x>0),\quad f(0)=0 .
\]
Again the polynomial $y$, now at the origin, contradicts
Corollary~\ref{cor:slack}. On $\Phi(K)$ the previous estimate
applies for $h\le r^{l+1}$. For $h>r^{l+1}$ put
$\delta=r^{l+1}$. There is an included ball of radius comparable
to $\delta$ within $O(\delta)$ of the anchor. To see this before
shearing, move down by $\delta/2$ and move the horizontal
coordinate into $[c\delta,1-c\delta]$ by at most $c\delta$.
A ball of radius $c\delta$ fits if $c$ is small in terms of
the Lipschitz constant of $f$. The bi-Lipschitz shear preserves
this assertion up to constants. The resulting ball is in the
$r$-ball for small $r$. Scaling there costs $O(\delta^{-n})$
at the anchor, since the scaled displacement is bounded.
This too gives \eqref{eq:box}.
\end{proof}

The example persists in higher dimensions by taking products
with cubes, as follows also from Corollary~\ref{cor:prod}.

\section{Comparison on shrinking complex neighborhoods}\label{sec:psh}

Use depth as the scale parameter from now on. Put
$\B_s(a)=\B(a,e^{-s})$ in $\C^d$ and
$A_s=\bigcup_{a\in A}\B_s(a)$. Balls on the real slice retain
the notation $B(a,r)$ with the radius specified directly.

\begin{definition}\label{def:tube}
Say that $A$ satisfies comparison at $(p,c)$, where $p>1$
and $0<c<1$, if there are $k>1$, $s_0$ such that for every
$a\in A$ and $s\ge s_0$ every nonpositive plurisubharmonic
function $u$ on $\B_{s/k}(a)$ satisfies
\begin{equation}\label{eq:tube}
     u\le-1\ \text{on } A_{ps}\cap\B_{s/k}(a)
       \quad\Longrightarrow\quad
     u\le-c\ \text{on } \B_s(a).
\end{equation}
Increasing $k$ makes the hypothesis stronger, since the test
function must be defined and satisfy the bounds on a larger ball.
\end{definition}

\begin{theorem}[Two depths]\label{thm:psh}
For compact $A\subset\R^d$ the following are equivalent.
\begin{enumerate}
\item $A$ has $\EP$.
\item Comparison holds for every $p>1$, $c<1$ with $c>0$.
\item Comparison holds for $p=2$ and every $0<c<1$.
\item For some $c>0$ comparison holds for an unbounded set of $p$.
\end{enumerate}
\end{theorem}

The auxiliary ball in Definition~\ref{def:tube} is local. In
particular a well-behaved component some distance away cannot
mask a failure of extension near an isolated point.

\subsection{From extension to comparison}
We use a standard consequence of the Ohsawa--Takegoshi theorem,
in the form used in the proof of
\cite[Theorem 14.2(a)]{Dem}. On the unit ball $D\subset\C^d$,
if $u$ is plurisubharmonic, $m>0$, $z\in D$ and $u(z)>-\infty$,
there is a holomorphic function $f$ such that
\begin{equation}\label{eq:ot}
       \int_D |f|^2 e^{-2mu}\le1,\qquad
       |f(z)|\ge c_d e^{mu(z)}.
\end{equation}
The constant is independent of the weight and the evaluation point.
On an arbitrary ball we use this statement after rescaling to the
unit ball, so integration is with volume divided by the radius to
the power $2d$. One may replace $u$ by $\max(u,-1)$ throughout
the comparison problem.

\begin{proof}[Proof that (i) implies (ii)]
Fix $p,c$ and choose $H$ and an integer $q$ with
\[
                          cH<q<H-dp .
\]
For example first choose $(1-c)H>dp+2$.
Take $k$ twice the parameter of Lemma~\ref{lem:read} for
order $q$. Write $R=e^{-s/k}$, and apply \eqref{eq:ot} on
$\B(a,R)$ at an arbitrary point $z\in\B_s(a)$ with $m=Hs$.
Since $u\le0$, the mean inequality gives $|f|\le C_d$ on
$\B(a,R/2)$. For $x\in A\cap\B(a,R/2)$ the hypothesis on
$u$ holds throughout $\B_{ps}(x)$ for large $s$, so
\[
                 |f(x)|\le C_d(R e^{ps})^d e^{-Hs}
                           \le C_d e^{-qs}.
\]
Now $\B_{2s/k}(a)\subset\B(a,R/2)$. Thus \eqref{eq:read}
gives $c_d e^{Hsu(z)}\le |f(z)|\le C e^{-qs}$.
As $q/H>c$, this proves \eqref{eq:tube} uniformly for large $s$.
\end{proof}

\subsection{Local iteration and the converse}
We record the loss of domain in the iteration. Suppose
comparison holds at $(2,c)$. Fix $s\ge s_0$ large enough that
$R=e^{-s/k}\le1/2$. If $u\le0$ is plurisubharmonic on the
complex ball about $a\in A$ of radius $4R$ and $u\le-1$ on
its intersection with $A_{2^js}$, then
\begin{equation}\label{eq:iter}
                       u\le-c^j\quad\text{on }\B_s(a)
                       \qquad(j\ge0).
\end{equation}
For $j=0$ this is immediate. For the inductive step one needs
the bound $-c^{j-1}$ at each point of $A_{2s}$ in the
ball of radius $R$ about $a$. Such a point lies in
$\B_{2s}(b)$ for $b\in A$ with
$|b-a|<R+e^{-2s}$. The ball of radius $4R^2$ about $b$
fits in the original domain since $R+5R^2\le4R$.
Apply induction at depth $2s$ about $b$, then
\eqref{eq:tube} to $u/c^{j-1}$ about $a$.

\begin{proof}[Completion of Theorem~\ref{thm:psh}]
Clearly (ii) implies (iii). To get (iv) from (iii) fix
$j$ and choose $c$ so close to one that $c^j\ge1/2$.
Then \eqref{eq:iter} gives comparison at $(2^j,1/2)$,
since $4e^{-s/k}\le e^{-s/(2k)}$ for large $s$.
The parameter $k$ may depend on $j$.

Finally assume (iv) and fix $n\ge1$. Choose an available $p$
with $cp>2n$. Take an integer $l>pk$, $l\ge n$, and
$r^l=e^{-ps}$. For any polynomial $Q$ satisfying the
hypotheses of \eqref{eq:box} at an anchor $a$, a uniform
coefficient bound gives $|Q|\le C_l$ on $\B(a,1)$.
For large $s$,
\[
        A_{ps}\cap\B_{s/k}(a)
           \subset\bigcup_{b\in A\cap B(a,r)}\B_{ps}(b),
\]
since $e^{-s/k}+e^{-ps}\le r$. The first derivative bound
in the complex unit ball now gives $|Q|\le C'_l e^{-ps}$
on the left. With $C''_l\ge\max(C_l,C'_l)$ apply comparison
to $(ps)^{-1}\log(|Q|/C''_l)$. For $Q=0$ there is nothing
to prove. The low derivatives at $a$ are at most
$C e^{-(cp-n)s}\le C r^{lc/2}$ by Cauchy's estimates.
Lemma~\ref{lem:box} proves (i).
\end{proof}

\begin{corollary}\label{cor:prod}
A product of two nonempty compact real sets has $\EP$ if and
only if each factor has $\EP$ in its own ambient space.
\end{corollary}
\begin{proof}
Let $A,B$ have $\EP$. For fixed $p,c$ use comparison in each
factor at $(p+1,\sqrt{c})$, with a common $k$.
For a test on the product take outer parameter $2k$.
The two balls of radii $e^{-s/k}$ fit as a product inside the
outer ball for large $s$, and
$A_{(p+1)s}\times B_{(p+1)s}\subset(A\times B)_{ps}$.
Holding the second variable in $B_{(p+1)s}$ in its ball, apply
comparison to the first slice. Now hold the first variable in
the resulting inner ball, divide the function by $\sqrt c$,
and apply comparison in the second variable. Restrictions to
these complex slices are plurisubharmonic or identically
$-\infty$. Conversely apply comparison for the product to
functions depending on only one variable, choosing any fixed
anchor in the other factor.
\end{proof}

\section{Local polynomial growth and covering numbers}\label{sec:tubes}

For a bounded set $E$ write $N(E,r)$ for the least number of
real balls of radius $r$ covering it. The following local statement
gives the upper half of Theorem~\ref{thm:growth}(i).

\begin{theorem}\label{thm:local}
Let $A$ be compact with $\EP$ in $\R^d$. For every $g>1$
there are constants $C,L_0$ such that for all $a\in A$,
$L\ge L_0$, $n\ge1$ and all complex polynomials of total
degree at most $n$,
\begin{equation}\label{eq:localgrowth}
       \|P\|_{\B_L(a)}\le
       \exp(C L n^g)\,\|P\|_{A\cap B(a,e^{-L})}.
\end{equation}
Consequently for each $\eps>0$ there is $c_\eps>0$ with
\begin{equation}\label{eq:cover}
 N(A\cap B(a,e^{-L}),e^{-T})
      \ge c_\eps (T/L)^{d-\eps}\qquad(T\ge L\ge L_0).
\end{equation}
The initial depth $L_0$ may depend on $\eps$.
\end{theorem}

\begin{proof}
Take $c=2^{1/g}/2$ and choose $k,s_0$ for comparison at $(2,c)$.
Normalize a nonzero $P$ to have norm one on $\B_L(a)$.
Suppose its norm on $A\cap B(a,e^{-L})$ is at most $e^{-T}$.
We will show $T\le C L n^g$ with constants independent of $P$.
Set $s=4kL$, increasing $L_0$ so that $s\ge s_0$ and the ball of
radius $4e^{-s/k}$ about $a$ is contained in $\B_{2L}(a)$.
It suffices to consider $T\ge s$.

For $z\in A_T\cap\B_{2L}(a)$ there is $b\in A\cap B(a,e^{-L})$
within $e^{-T}$ of $z$. The complex derivative on the segment
is bounded by $C_d e^L$, by Cauchy's inequalities. Therefore
\[
                    |P(z)|\le(1+C_d e^L)e^{-T}\le e^{-T/2}.
\]
In the opposite direction, on concentric complex balls we have
\[
            1\le e^{n(s-L)}\|P\|_{\B_s(a)} .
\]
Indeed on each complex line through $a$ this is the maximum
principle for the reversed polynomial. In particular there is a
point in $\B_s(a)$ with $\log|P|\ge-2ns$.

Choose $j\ge1$ with $2^{j-1}s\le T<2^j s$. Since
$A_{2^j s}\subset A_T$, apply \eqref{eq:iter} to
$(2/T)\log|P|$ on $\B_{2L}(a)$. It follows that
\[
             (2c)^j s/4\le c^j T/2\le 2ns,
             \qquad T\le (8n)^g s .
\]
This proves \eqref{eq:localgrowth}, including impossibility of
zero norm on the real sample set.

For \eqref{eq:cover} we may assume $T\ge4L$. Cover the real
patch by $N$ balls of radius $e^{-T}$. Let $n$ be the least
integer with $D_n>N$, and choose a nonzero polynomial of degree
at most $n$ vanishing at one point of the patch in each
nonempty ball. Normalize on $\B_L(a)$. On the smaller real
patch of radius $e^{-2L}$ the same derivative estimate as
above gives $|P|\le 2 C_d e^{L-T}$. To use
\eqref{eq:localgrowth} at depth $2L$, the reversed-polynomial
bound gives $\|P\|_{\B_{2L}(a)}\ge e^{-n L}$.
Thus $T\lesssim_g L n^g$. Since $N\ge D_{n-1}\ge n^d/d!$,
this gives the exponent $d/g$. Take $g$ close to one.
\end{proof}

Equivalently, for a nonempty set, after rescaling to diameter at most
$e^{-2}$ the lower Assouad dimension for the metric
$1/\log(1/|x-y|)$ is at least $d$, with the diagonal value
defined as zero. The metric assertion follows from concavity
of $1/\log(1/r)$ on $[0,e^{-2}]$ after continuous extension
at zero. The difference between covering balls centered on
the set and in the ambient space changes the scales only by
constant factors. We give sharp examples in
Section~\ref{sec:cantor}.

\begin{corollary}\label{cor:global}
For a nonempty compact $A$ with $\EP$, every $g>1$ admits
a $C_g$ such that
\begin{equation}\label{eq:global}
                          M_n(A)\le\exp(C_g n^g)
                   \qquad(n\ge1).
\end{equation}
\end{corollary}
\begin{proof}
Fix $L=L_0$ and apply Cauchy's inequalities at each real
anchor in \eqref{eq:localgrowth}. The constant factor depending
on $d,L$ is absorbed by increasing $C_g$.
\end{proof}

\section{A second proof on the line}\label{sec:elementary}

Here we obtain \eqref{eq:global} directly from
Theorem~\ref{thm:product}, with no complex extension theorem.
The iteration itself is metric. Rescale so that
$\diam A\le e^{-1}$, and for $T\ge1$ write
\[
 h_T(x,y)=-\log\max(e^{-T},|x-y|),\qquad
 V_T(x;Z)=\sum_{z\in Z}h_T(x,z)
\]
for a finite list $Z$ of points of $A$, counting repetitions.
In particular $1\le h_T\le T$ on $A^2$.

\begin{proposition}[Transfer of potentials]\label{prop:transfer}
A compact subset $A$ of the line of diameter at most $e^{-1}$
has $\EP$ if and only if there is $C\ge1$ such that for
each integer $p\ge2$ there exist $\beta_p>0$ and $T_p$ with
the following property. For every $T\ge T_p$, $a\in A$ and
finite list $Z$ in $A$ there is
$b\in A\cap B(a,e^{-\beta_p T})$ with
\begin{equation}\label{eq:transfer}
                   V_{pT}(b;Z)\le C V_T(a;Z).
\end{equation}
For necessity one may replace the counting measure of the
list by any finite positive measure on $A$.
\end{proposition}

\begin{proof}
Use the product inequalities at $t=e^{-T}$ with the nodes
localized, allowing the row budget $Bp$. Put $U=pT$,
$s_i=h_T(a,b_i)$ and $S=\sum_i s_i\ge U$. For each row
\[
            \sum_i h_U(b_i,b_j)\le (B+1)U
\]
by the lower product bound and the diagonal term. Given
$y\in A$ choose a nearest node $b_j$. The triangle inequality
gives $|b_i-b_j|\le2|b_i-y|$, so
\[
        \sum_i h_U(b_i,y)\le (B+1)U+\#\{b_i\}
                             \le(B+2)S .
\]
For each node,
$\min(s_i,h_U(b_i,y))\le h_T(a,y)+\log 2$, again by the
triangle inequality. Thus
\begin{align*}
 \sum_i s_i h_U(b_i,y)
   &\le 2h_T(a,y)\sum_i(s_i+h_U(b_i,y))\\
   &\le 2(B+3) S h_T(a,y).
\end{align*}
Integrating and taking the average with weights $s_i/S$
proves \eqref{eq:transfer}. The constant does not involve
the cardinality bound or $\beta_p$.

Conversely fix $q\ge1$, take $p=\lceil 2C q\rceil$, and
maximize \eqref{eq:ext} on the patch in the proposition
with $t=e^{-T}$. The rows have product at least $e^{-pT}$ and
the size is bounded in terms of $p,\beta_p$. For every $b$ in
this patch the product with all the nodes is at most $e^{-pT}$
by insertion. Hence the sum $V_{pT}(b;Z)$ with the nodes as
list is at least $pT$. Indeed a clipped term already suffices,
and otherwise one simply takes logarithms. By \eqref{eq:transfer}
we get $V_T(a;Z)\ge qT$. Since $p\le(2C+1)q$, this is
the weak product test.
\end{proof}

\begin{proof}[Direct proof of Corollary~\ref{cor:global} on the line]
We use only the two products with a uniform row budget, with
no restriction on the location or number of nodes beyond
finiteness. Fix $g>1$, put $\delta=(g-1)/g$ and choose $p$
so large that $C=2(B+3)\le p^\delta$. Start at a depth
$T_0\ge1$ for which the estimates hold thereafter. Iteration
gives, for any list of $n\ge1$ poles,
\[
        \inf_A V_{T_0 p^j}(\cdot;Z)\le C^j n T_0.
\]
For $T\ge1$, using $p^i\le T<p^{i+1}$ and monotonicity yields
$\inf_A V_T(\cdot;Z)\le C T^\delta nT_0$.
At $T=((CT_0+1)n)^g$ the right side is strictly below $T$.
At a witnessing point no term can have been clipped. We conclude
that for all such lists
\begin{equation}\label{eq:poles}
          \max_{x\in A}\prod_{z\in Z}|x-z|>\exp(-C_g n^g).
\end{equation}

Choose $n+1$ Fekete points in $A$, maximizing the absolute
Vandermonde determinant. There are at least $n+1$ points, as
also follows from \eqref{eq:poles} when $A$ is nonempty.
Replacement shows that each absolute Lagrange denominator
equals the maximum in \eqref{eq:poles} for the other $n$
points. Each numerator is a product of $n$ linear factors
of modulus at most one on the set. Thus for $\deg P\le n$ and
$0\le k\le n$ simultaneous differentiation gives
\begin{equation}\label{eq:allorders}
  \|P^{(k)}\|_A
      \le (n+1) k!\binom nk \exp(C_g n^g)\|P\|_A .
\end{equation}
This gives the asserted first derivative bound.
\end{proof}

\begin{proposition}[Above the logarithmic threshold]\label{prop:logabove}
Suppose a compact subset of the line satisfies
\eqref{eq:cover} with some fixed exponent strictly larger
than one in place of $d-\eps$. Then it has $\EP$.
\end{proposition}
\begin{proof}
Fix a large integer $J$ and an integer $N>2J$.
The exponent assumption allows them to be chosen so that at
every sufficiently large depth $s$, each patch of radius
$e^{-s}$ centered on the set contains $N$ centers with
pairwise distances at least $4e^{-Js}$, lying within
$e^{-s}/2$ of its center. Indeed apply the covering bound at
depths $s+\log2$ and $Js-\log4$ and take a maximal separated
family. The closed child balls of radius $e^{-Js}$ fit in the
parent and are separated by at least $e^{-Js}$.

Start at $s=T$ about the anchor and iterate down $\ell$ levels,
with $p\le N^\ell<Np$ for $p>1$. Take one node per leaf.
The first product is at most $e^{-pT}$. In any row, at most
$N^{\ell-i}$ other leaves first separate from it at the
$(i+1)$st split. Thus the negative logarithm of the row product
is at most
\[
       \sum_{i=0}^{\ell-1}N^{\ell-i}J^{i+1}T
                   \le 2JNpT .
\]
This proves the weak product test. The case $p=1$ follows
directly by taking the anchor.
\end{proof}

\section{The critical logarithmic dimension}\label{sec:cantor}

Consider a binary Cantor set $K$ with level $j$ intervals of
length $\ell_j=e^{-q_j}$, starting at $j=0$. Assume $q_0\ge1$
and $\ell_{j+1}\le\ell_j/3$. At each step take the two end
intervals. Two points first separated at the split of a level
$j$ interval have distance between $\ell_j/3$ and $\ell_j$.
The same proofs work when these distances are only comparable
to $\ell_j$ with fixed constants, by bi-Lipschitz equivalence.

\begin{theorem}\label{thm:cantor}
For this model $\EP$ is equivalent to
\begin{equation}\label{eq:windowcost}
     \lim_{h\to\infty}\liminf_{j\to\infty}
          \sum_{\nu=1}^h 2^{\nu-1}\frac{q_{j-\nu}}{q_j}
             =\infty .
\end{equation}
\end{theorem}

Writing $E_j=2^{-j}q_j$, the sum is
$(E_{j-1}+\dots+E_{j-h})/(2E_j)$.
This is the backward-sum condition in
Goncharov and Ural \cite[(5), (9)]{GU}, in the present notation.
Their result treats the polynomially defined family $K(\gamma)$.
For binary endpoint sets Goncharov already proved this criterion
under $\ell_{j+1}\le\ell_j/4$ and an eventual lower bound
$1+\delta$ on the ratios of successive logarithmic depths after
normalizing the initial length, for some $\delta>0$
\cite[Theorem~1, (2)--(3)]{Gon07}. Indeed, in that normalization
$\pi_{n,k}=E_{n+k}/E_n$ in his notation. The uniform limit in
his (3) is equivalent to \eqref{eq:windowcost} by retaining
the last $h$ terms in a longer sum. Adding a fixed constant to
the depths does not affect the limit at fixed $h$.
Our distance argument allows $\ell_{j+1}\le\ell_j/3$ and
ratios of successive depths approaching one.

\begin{proof}
Suppose \eqref{eq:windowcost} holds. Fix $p\ge1$, put
$t=e^{-T}$ and take $j$ minimal with $q_j\ge T$.
For large $T$ there is an $h$ bounded in terms of $p$ for which
\[
               S_j(h)=\sum_{\nu=1}^h2^{\nu-1}q_{j-\nu}\ge pT.
\]
Take the first such $h$. The first summand is less than $T$
and each subsequent summand is at most twice the preceding one.
Thus $S_j(h)\le3pT$.
In the level $j-h$ interval of the anchor choose a point of
$K$ in each level $j$ interval, using the anchor in its own.
There are $2^{\nu-1}$ other nodes at the split of the level
$j-\nu$ ancestor of each node. The sum of the depths
$h_T(a,b_i)$ is at least $S_j(h)$, since $q_{j-1}<T$.
The negative logarithm of any row product is at most
$S_j(h)+(2^h-1)\log3\le4pT$ for large $T$.
The weak product test applies with $B=4$.

If \eqref{eq:windowcost} fails, pass to a sequence $j\to\infty$
along which the partial sums divided by $q_j$ are bounded
through lengths tending to infinity. By diagonal extraction we
may assume
\begin{equation}\label{eq:limits}
        q_{j-\nu}/q_j\longrightarrow r_\nu,\qquad
        \sum_{\nu\ge1} 2^{\nu-1}r_\nu<\infty .
\end{equation}
Suppose there were certificates with a fixed budget $B$.
For fixed $p$ take $T=q_j/(2Bp)$ and any anchor. No two nodes
can lie in one level $j$ interval. Otherwise a row product would
be at most $e^{-q_j}<e^{-BpT}$, since other distances are at
most one. There are at most $N_p$ nodes. For each fixed $h$
the anchor's own interval contributes at most $T$ to the
depth sum. Splitting the other nodes at their common ancestors
with the anchor gives
\[
 pT\le T+
   \sum_{\nu=1}^h 2^{\nu-1}\min(T,q_{j-\nu}+\log3)
   +N_p(q_{j-h}+\log3).
\]
Divide by $q_j$, first let $j\to\infty$, then $h\to\infty$
with $p$ fixed. We obtain
\[
       \frac1{2B}\le
       \frac1{2Bp}+\sum_{\nu\ge1}2^{\nu-1}
                         \min\left(\frac1{2Bp},r_\nu\right).
\]
The right side tends to zero as $p\to\infty$, by
\eqref{eq:limits}. The order of limits removes any dependence
on how large $N_p$ needs to be.
\end{proof}

\begin{example}[Equality in the covering exponent]\label{ex:critical}
Take $q_j=2^j E_j$ with $E_j\ge2$ nondecreasing and
\begin{equation}\label{eq:uniformsub}
   \log(E_{j+h}/E_j)=o(h)\qquad\text{uniformly in }j.
\end{equation}
Then the lower Assouad dimension in the logarithmic metric is
exactly one. Indeed consecutive $q_j$ ratios are bounded, and
$q_{j+h}/q_j\le C_\eta 2^{(1+\eta)h}$ for every $\eta>0$.
For depths $T\gg L$ let $m$ be the least index with $q_m\ge L$
and $n$ the largest with $q_n\le T-\log 7$.
The level $m$ interval of the anchor lies in the patch, and its
$2^{n+1-m}$ level $n+1$ intervals are separated by more than
$2e^{-T}$. Since $q_m\lesssim L$ and $q_n\gtrsim T$, this
gives every exponent below one. The reverse bound follows
by covering the whole set at $T=q_j$ by $2^j$ balls, with
$L$ fixed.

Constant $E_j$ gives $\EP$, and the $d$-fold product has
$\EP$ and logarithmic lower dimension exactly $d$ by
Theorem~\ref{thm:local} and the product cover. To get a
failure in dimension one, start with $E_0=E_1=2$ and on each
block $2^{i-1}\le j\le2^i$, $i\ge1$, impose
\[
      \log E_{2^i}-\log E_j=\sqrt{2^i-j}.
\]
This defines the block from its left endpoint. A subinterval
of length $h$ within a block has increment at most $\sqrt h$.
For intervals crossing blocks there are at most two partial
blocks and the square roots of the full block lengths form a
geometric progression. Thus \eqref{eq:uniformsub} holds.
Along $j=2^i$ the limits in \eqref{eq:limits} are
$2^{-\nu}e^{-\sqrt\nu}$. Hence $\EP$ fails despite the
same logarithmic dimension. In both cases the ordinary
Hausdorff dimension is zero by the level covers.
\end{example}

\section{Realization on the fast side}\label{sec:fast}

The next estimate locates a whole block of Markov factors at
one scale. The error $O(n)$ in the logarithm is useful when the
scales grow faster than $2^j$. For comparison see
\cite[Theorem 4.5]{GP} for higher derivative estimates on
$K^\alpha$.

\begin{lemma}\label{lem:plateau}
In the binary model of Section~\ref{sec:cantor}, suppose
$q_{j+1}\ge2q_j$ and $q_0\ge2$. Uniformly for
$2^j\le n<2^{j+1}$,
\begin{equation}\label{eq:plateau}
             q_j-o(1)\le\log M_n(K)\le q_j+O(n).
\end{equation}
\end{lemma}
\begin{proof}
Take one root $z_i$ in $K$ in each level $j$ interval and put
$P(x)=\prod_i(x-z_i)$. For $j\ge1$ the roots are separated
by $\ell_{j-1}/3$. For $x$ in the interval containing $z_i$
we have
\[
 |P(x)|\le \ell_j |P'(z_i)|
           \left(1+3\ell_j/\ell_{j-1}\right)^{2^j-1}.
\]
The last factor tends to one since $2^j e^{-q_{j-1}}\to0$.
This proves the lower estimate.

For the upper estimate take one interpolation node in each
level $j+1$ interval, so there are $m=2^{j+1}$ nodes. Put
$B=\prod_{i=0}^j\ell_i^{2^{j-i}}$.
Each absolute Lagrange denominator is at least $3^{-(m-1)}B$.
For any $x\in K$ the list of distances to all nodes has
upper bounds consisting of the $m-1$ factors of $B$ and
one extra $\ell_{j+1}$. Each product in a differentiated
numerator omits two nodes. The two smallest upper bounds are
$\ell_{j+1},\ell_j$, so each remaining product is at most
$B/\ell_j$. Summing gives
$M_n(K)\le m(m-1)3^{m-1}/\ell_j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growth}(i)]
Necessity follows from Corollary~\ref{cor:global}.
Assume \eqref{eq:fast} and put
\[
  V_j=1+2^{-j}\max_{2^j\le n<2^{j+1}}\log^+ U_n,\qquad
  v_j=\log V_j .
\]
Thus $v_j=o(j)$, since \eqref{eq:fast} holds for every
$\eps>0$. Set
\[
        E_j=2\exp\left(\sum_{i=1}^j
           \left(i^{-1/2}+\sup_{h\ge i}\frac{v_h}{h}\right)\right),
          \qquad q_j=2^j E_j .
\]
The increments of $\log E_j$ tend to zero. Also $E_j/V_j\to
\infty$, since each of the first $j$ suprema is at least
$v_j/j$. In \eqref{eq:windowcost} the limit for fixed $h$
is $h/2$. Thus the binary set has $\EP$. The lower bound in
\eqref{eq:plateau} shows that
$\log M_n(K)-\log U_n\to+\infty$ through \emph{all} degrees.
In dimension $d>1$ take the product with $[0,1]^{d-1}$ and
use Corollaries~\ref{cor:balls} and \ref{cor:prod}, testing by
polynomials of the first coordinate.
\end{proof}

For $q_j$ proportional to $2^j$, the growth in
\eqref{eq:plateau} is exponential, as for the model $K^2$
of \cite{GP} (rescaling and a finite initial change of the
intervals do not affect these estimates). For $E_j=j+2$,
the property persists but $\log M_n(K)$ has order $n\log n$.
Both sets have logarithmic lower dimension one. The second
already exceeds every fixed exponential, in particular the
comparison $\exp(2n)$ discussed in \cite[p.~56]{Gon25}.

\section{Moving the derivative to a point of contact}\label{sec:peak}

The sequence $M_n$ is nondecreasing. To control comparisons
that oscillate, we need information about $M_k/k^2$ at every
later index $k$. Composing with a Chebyshev polynomial gains
a square at a point where the inner polynomial attains its norm.
The derivative being estimated can be large at a different
point. We first arrange both properties at once.

\begin{lemma}[Translation]\label{lem:peak}
Let $P\in\Pn_n(\R^d)$ with $\|P\|_A\le1$, $a\in A$,
$|v|=1$, and $M=|D_v P(a)|>0$. A scalar multiple $Q$ of
a translate of $P$ and a point $x\in A$ satisfy
\[
            Q(x)=\|Q\|_A=1,\qquad |D_vQ(x)|\ge M/(8n).
\]
\end{lemma}

\begin{proof}
Set $h=4n/M$. Bernstein's inequality at the center of
$[-h,h]$ applied to $t\mapsto P(a+tv)$ gives
$\max_{|t|\le h}|P(a+tv)|\ge4$. Choose $w=v$ or $-v$
so that
\[
  B=\max_{y\in A,\ 0\le r\le h}|P(y+rw)|\ge 3 .
\]
Maximize $|P(y+rw)|-Br/(2h)$ over the same compact set,
say at $(x,t)$. The maximum is at least $B/2>1$, hence
$t>0$, and $P(\cdot+tw)$ attains its norm on $A$ at $x$.
The derivative from the left at $t$ gives
\[
        |D_wP(x+tw)|\ge B/(2h)\ge |P(x+tw)|/(2h).
\]
This includes $t=h$. Divide the translate by $P(x+tw)$.
\end{proof}

\begin{proposition}\label{prop:tail}
For any nonempty compact $A\subset\R^d$ and $k\ge n\ge1$,
\begin{equation}\label{eq:tail}
                    \frac{M_k(A)}{k^2}\ge
                    \frac{M_n(A)}{32n^3}.
\end{equation}
\end{proposition}
\begin{proof}
Let $l=\lfloor k/n\rfloor\ge k/(2n)$. With the notation
of Lemma~\ref{lem:peak}, the polynomial $T_l(Q)$ has degree
at most $k$ and norm at most one, where $T_l$ is the
Chebyshev polynomial of the first kind. As $T_l'(1)=l^2$,
its directional derivative at $x$ has modulus at least
$l^2 M/(8n)$. Take the supremum over $a,v,P$. No existence
of an extremizing polynomial is required.
\end{proof}

\subsection{The interval estimates used here}\label{sec:interval}
We recall short interpolation proofs of the two classical
estimates, to make the constants and the derivative orders
unambiguous. For $\|P\|_{[-1,1]}\le1$ and $\deg P\le n$,
\[
                         |P'(0)|\le n,\qquad |P'(1)|\le n^2 .
\]
Use $x_i=\cos(i\pi/n)$, $0\le i\le n$, and
$W(X)=\prod_i(X-x_i)$, $W_i=W/(X-x_i)$. The denominator
$W_i(x_i)$ has sign $(-1)^i=T_n(x_i)$.
At $1$ every $W_i'(1)$ is nonnegative, so the sum of the
absolute values of the differentiated basis functions is
$T_n'(1)$. For odd $n$, $W$ is even, no node is zero, and
$W_i'(0)=-W(0)/x_i^2$. Again all numerator derivatives have
the same sign, so the sum is $|T_n'(0)|=n$. For even $n$
use the odd part of $P$, of degree at most $n-1$. Reflection
gives the estimate at the other endpoint as well. Consequently
on any interval of length $b>0$, using the longer of the two
subintervals at each point, one has
\begin{equation}\label{eq:interval}
                  \|P'\|\le(4n^2/b)\|P\|.
\end{equation}
This slightly larger constant suffices below.

\section{The slow side, including irregular sequences}\label{sec:slow}

We include a direct localization argument for the classical
implication from polynomial Markov growth to $\EP$
\cite{Ple}. It explains why no information on the constants
for increasing derivative orders is needed.

\begin{lemma}\label{lem:poly}
If $M_n(A)\le C n^b$ for all $n\ge1$, for a nonempty compact
$A\subset\R^d$ and $b\ge1$, then $A$ has $\EP$.
\end{lemma}
\begin{proof}
By a similarity assume $\diam A\le1$. Fix $n$ and take an
integer $l\ge 6(b+1)n$. For $Q$ as in \eqref{eq:box} put
\[
            L=\lceil r^{-3}\rceil,\qquad
            P(x)=Q(x)(1-|x-a|^2)^L .
\]
On $A$ outside $B(a,r)$ the second factor is bounded by
$e^{-1/r}$ and $|Q|\le C_{d,l}$. Thus $\|P\|_A\lesssim r^l$.
Iteration of the Markov inequality for the coordinate
derivatives through order $n$ costs at most
$C_n(l+2L)^{bn}$. This remains valid for vanishing norms by
homogeneity. At $a$ the derivatives of $(1-|x-a|^2)^{-L}$
through order $n$ are $O_n((L+1)^n)$ by the binomial expansion.
Hence the derivatives of $Q$ there through order $n$ are
$O(r^{l-3(b+1)n})$, proving \eqref{eq:box} with
$\gamma=1/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growth}(ii)]
If $M_k(A)\le C U_k$ eventually, then \eqref{eq:tail} gives
$M_n(A)\le32C n^3 b_n$ for all sufficiently large $n$.
A polynomial bound on $b_n$ would imply $\EP$ by
Lemma~\ref{lem:poly}.

Suppose now that $b_n$ has no polynomial upper bound. Pick
strictly increasing integers $n_j\ge2^j$, $j\ge1$, with
\begin{equation}\label{eq:bchoice}
                        b_{n_j}\ge n_j^{j^2+20}.
\end{equation}
Write $I_j=[2^{-j},2^{1-j}]$, let $a_j$ be its midpoint,
and put $d_j=2^{-j-5}n_j^{-2}$. In each block $I_j$ remove
the open interval of radius $d_j$ about $a_j$, then restore
the closed interval of radius $d_j^{j+1}$ with that center.
Let $K$ be the union of the retained pieces and $\{0\}$.
It is compact. In the ball of radius $d_j/2$ about $a_j$
the polynomial $x-a_j$ is bounded on $K$ by $d_j^{j+1}$
but its derivative is one. This violates
Corollary~\ref{cor:slack} for $n=1$ and any fixed $m$
on taking $j$ large. Thus $K$ does not have $\EP$.

Fix $n_j\le n<n_{j+1}$ and let $P$ have degree at most $n$
and norm at most one on $K$. In the first $j$ blocks every
retained component interval has length at least $d_j^{j+1}$.
On each of these \eqref{eq:interval} bounds the derivative by
$4n^2 d_j^{-(j+1)}$. On $I=[0,2^{-j}]$, every point lies
within $d_{j+1}$ of $K\cap I$. Put $H=\|P\|_I$.
By \eqref{eq:interval} and the mean value theorem,
\[
             H\le 1+4n^2\,2^j d_{j+1} H\le1+H/16.
\]
Hence $H\le2$ and the derivative on this whole interval is
bounded by $8n^2 2^j$. Since $d_j^{-1}\le32 n_j^3$, we get
\begin{equation}\label{eq:slowexample}
     \frac{M_n(K)}{U_n}
       \lesssim \frac{(32n_j^3)^{j+1}}{b_{n_j}}\longrightarrow0
\end{equation}
by \eqref{eq:bchoice}. This estimate uses the entire block
starting at $n_j$, independently of the next selected index.

For $d>1$ take $K\times[0,1]^{d-1}$, which lacks $\EP$
by Corollary~\ref{cor:prod}. Coordinate slices give a derivative
bound $M_n(K)$ for the first direction and $4n^2$ for each
remaining direction. This proves the desired comparison in
every dimension.
\end{proof}

\section{Holomorphic tests for real planar extension}\label{sec:complex}

For $K\subset\C$ infinite and compact let $M_n^{\rm hol}$ be
defined using $|P'(z)|$ for polynomials in $z$ alone. We keep
the full real $\EP$ in the ambient plane. This distinction
matters when interpreting a question stated using holomorphic
polynomials, such as \cite[Problem~4]{AG}. For compact subsets
of the real line with their one-dimensional jets,
Theorem~\ref{thm:growth} already applies.

\begin{theorem}\label{thm:hol}
For arbitrary positive $U$ the following hold.
\begin{enumerate}
\item Some plane compact set $K$ with real $\EP$ satisfies
$U\prec M^{\rm hol}(K)$ if and only if
$\log^+U_n=O(n^\theta)$ for \emph{some} $\theta<1$.
\item Some infinite plane compact set without real $\EP$
satisfies $M^{\rm hol}(K)\prec U$ if and only if $n=o(U_n)$.
\end{enumerate}
\end{theorem}

\subsection{A uniform logarithmic potential}
We first describe the effect of the exponent two in
\eqref{eq:cover}. For all large $s$ and $z\in K$ with
$K$ satisfying real $\EP$, there is a probability measure
$\mu$ supported on $K\cap B(z,e^{-s})$ such that for every
$w\in\C$,
\begin{equation}\label{eq:logmass}
        \mu(B(w,e^{-t}))\le C(s/t)^\alpha \qquad(t\ge s)
\end{equation}
with fixed $C$ and $\alpha>1$. Indeed use the splitting
argument of Proposition~\ref{prop:logabove} with some
$J,N$ satisfying $N>2J$, distributing mass equally among
the children. At depths $J^i s\le t<J^{i+1}s$ a ball
meets at most two level $i$ pieces (one if the separation
constant is increased). This proves \eqref{eq:logmass} with
$\alpha=\log N/\log J$. In particular
\[
       \sup_w\int\log^+\frac1{|w-x|}\,d\mu(x)
          \le s+\int_s^\infty C(s/t)^\alpha\,dt\le C_0 s .
\]
The omitted tail after truncation at any $T\ge s$ tends to
zero uniformly in $w$ for fixed $s$. The logarithmic
potential is consequently continuous, by uniform approximation
on compact sets by continuous truncated potentials.

\begin{proof}[Upper bound for Theorem~\ref{thm:hol}(i)]
Fix $z\in K$, $L$ large, and take the measure above for
$s=2L$. Write $D_L=\{w:|w-z|<e^{-L}\}$ and
\[
       W(w)=\int\log\frac{3e^{-L}}{|w-x|}\,d\mu(x).
\]
On $\overline D_L$ we have $W\le C_1L$. On $\partial D_L$
we have $W\le\log6$, whereas on $D_{2L}$ we have $W\ge L$.
The function is harmonic off the support.

For $\|P\|_K\le1$, $\deg P\le n$, put
$U_z(L)=\log^+\|P\|_{D_L}$. The maximum principle in
$D_L\setminus K$ gives
\[
        \log|P|\le U_z(L)
               \left(1-\frac{W-\log6}{C_1 L}\right).
\]
Indeed the factor on the right is nonnegative on $K$ and
at least one on the outer circle. Consequently
$U_z(2L)\le (1-c) U_z(L)$ for a fixed $0<c<1$, uniformly
in $z$. At one fixed large $L_0$ we have
$U_z(L_0)\lesssim n$. To see this, use a measure
\eqref{eq:logmass} at fixed depth, integrate $\log|P|\le0$
on $K$, and subtract the integral from $\log|P(w)|$.
Each root $\zeta$ contributes at most a constant to
$\log|w-\zeta|-\int\log|x-\zeta|\,d\mu(x)$ for $w$ in a
fixed bounded neighborhood of $K$, by the potential bound for
bounded roots and direct comparison for distant roots.
Constants and the zero polynomial cause no difficulty.

Iteration and monotonicity give
$U_z(T)\le C n T^{-\beta}$ for some $\beta>0$.
Cauchy's inequality at radius $e^{-T}$ gives
$\log|P'(z)|\le T+C n T^{-\beta}$. Take
$T=n^{1/(1+\beta)}$ for large $n$. This proves the required
strictly sublinear power.
\end{proof}

\subsection{Disks realizing exponents near one}
\begin{proof}[Construction for Theorem~\ref{thm:hol}(i)]
Fix $1<\lambda<2$ and set
\[
   s_j=4\cdot2^j,\qquad a_j=e^{-s_j},\qquad
   K=\{0\}\cup\bigcup_{j\ge0}
             \overline{B}(a_j,e^{-H s_j})\subset\C ,
\]
where $H>2$ will be chosen large. This set has real $\EP$
by Corollary~\ref{cor:balls}. Here are the uniform details.
For an anchor in the $j$th disk with $a_j\ge r/4$, its
$r$-ball contains a subdisk of radius at least a constant
times $\min(r,(r/4)^H)$. For anchors in the remaining disks
and for zero, take the first $i$ with $a_i\le r/4$. Then
$a_i>(r/4)^2$ for small $r$ and that entire disk fits in
the ball. Thus exponent $2H$ suffices.

For $k\ge1$ use
\[
    P_k(z)=z\prod_{j<k}(1-z/a_j)^{m_j},\qquad
    m_j=\lceil(2\lambda)^{k-j}\rceil .
\]
We have $P_k'(0)=1$. On the $j$th disk with $j<k$ the $j$th
group of factors contributes at most $-(H-1)s_j m_j$ to
$\log|P_k|$. For $\ell>j$ the total positive contribution is
at most
\[
      \sum_{j<\ell<k} 2s_\ell m_\ell
                  \le 4s_j m_j\sum_{r\ge1}\lambda^{-r}.
\]
For $\ell<j$ use $\log|1-z/a_\ell|\le 2 e^{s_\ell-s_j}$.
Dividing the sum of these terms with their multiplicities by
$m_j$ gives an upper bound
\[
            4\sum_{r\ge1}(2\lambda)^r
                              \exp(-4\cdot2^{r-1})<\infty .
\]
This estimate retains the multiplicities of the earlier roots,
which can be very large. Taking $H$ large in terms of $\lambda$
gives $\log|P_k|\le -s_jm_j\le-s_k$ there. For $j\ge k$
all groups are earlier and the same summation with
$m_\ell\le2(2\lambda)^{j-\ell}$ gives $O(1)$ in total.
The initial factor $z$ gives $\log|P_k|\le -s_k+O(1)$.

It follows that $\log M_{n_k}^{\rm hol}(K)\ge s_k-O(1)$,
where $n_k=\deg P_k\asymp (2\lambda)^k$. Monotonicity fills
the intervening degrees, giving a lower bound of order
$n^{\log 2/\log(2\lambda)}$ for the logarithm. Choose
$\lambda$ close enough to one to exceed the prescribed exponent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hol}(ii)]
Powers of $z-z_0$ with $z_0$ one endpoint of a diametral
pair give $M_n^{\rm hol}\ge n/\diam K$. For the other
direction take the unit circle. It lacks real $\EP$ by the
polynomial $|z|^2-1$ and Corollary~\ref{cor:slack}.
Its factors are $O(n)$, since the reversed-polynomial bound
controls the norm on the disk of radius $1+1/n$ by $e$
times the norm on the circle. Apply Cauchy's inequality.
In fact the disk and the circle have identical holomorphic
factors by the maximum principle for $P$ and $P'$, and
opposite extension properties.
\end{proof}

\section{Values, multiplicities and a deletion test}\label{sec:ideals}

\subsection{The intermediate problem}
For a compact set $K\subset\R$ let $\mu:K\to
\{1,2,\ldots\}\cup\{\infty\}$ be infinite at every
accumulation point of $K$. Write
\begin{equation}\label{eq:Imu}
 I_\mu=\{f\in C^\infty(\R): f^{(j)}(x)=0
                     \text{ for }x\in K,\ 0\le j<\mu(x)\}.
\end{equation}
Our problem is whether the quotient map by $I_\mu$ has a
continuous linear right inverse. By the description of closed
ideals in one dimension recalled in \cite[\S2]{FJW}, this is
the general problem for closed ideals with compact zero set.
At an accumulation point a smooth function vanishing on $K$ is
automatically flat. Thus we may take multiplicity infinity
there without changing the ideal. For \emph{values only} take
multiplicity one at every isolated point. This is the smooth
restriction problem of \cite{FJW}. At the other extreme the
choice $\mu\equiv\infty$ gives full Whitney extension.

Assume for convenience that $\diam K\le1$, by scaling.
A finite multiset $S$ in $K$ is \emph{admissible} if its
multiplicity $m_S(x)$ never exceeds $\mu(x)$. A site $x$
is \emph{available} for $S$ if $m_S(x)<\mu(x)$.
Define
\[
    P_j(x,S)=\max_{\substack{T\le S\\|T|\le j}}
                       \prod_{z\in S-T}|x-z|,
       \qquad
    U_j(E,S)=\max_{\substack{x\in E\\x\ {\rm available}}} P_j(x,S)
                   \quad(E\subset K\text{ compact}).
\]
Here $T\le S$ means inclusion with multiplicities. The first
product retains the largest $(|S|-j)_+$ distances. We use
the value one for an empty product and zero for a maximum
over no available sites. Otherwise the latter maximum is
attained since the unavailable sites are finitely many
isolated points of $K$.

\begin{theorem}[Deletion test]\label{thm:trim}
The ideal \eqref{eq:Imu} is complemented if and only if
there exists an integer $b\ge0$ with the following property.
For every integer $n>b$ there are an integer $m\ge2n$ and
$r_0>0$ such that for every admissible $S$ with $|S|\le4m$,
every available $a\in K$ and every $0<r<r_0$, some available
$y\in K\cap B(a,r)$ satisfies
\begin{equation}\label{eq:trim}
                       r^m P_n(a,S)^2\le P_b(y,S).
\end{equation}
One may use just dyadic radii. Repetitions in $S$ are subject
only to the multiplicities. In particular in the values-only
case one can repeat an accumulation point.
\end{theorem}

The number $b$ has intrinsic meaning. For smooth $f$ put
\[
   D_j(f;E)=
    \sup_{\substack{L\ {\rm admissible\ in}\ E\\1\le |L|\le j+1}}
              |f[L]|,\qquad D_j(f)=D_j(f;K),
\]
where $f[L]$ denotes the Hermite divided difference. A repeated
site alone, $j+1$ times, gives $f^{(j)}(x)/j!$. Each seminorm
descends to the quotient. The admissible $b$ in the theorem
are exactly the orders for which $D_b$ is a dominating norm,
meaning
\begin{equation}\label{eq:dnmu}
       \forall n>b\quad\exists h\ge n,\ C>0\quad
                      D_n(f)^2\le C D_b(f)D_h(f)
                        \quad\text{for all smooth }f .
\end{equation}
In particular, at an isolated site $\mu(x)>b+1$ is impossible
when $D_b$ is dominating. Indeed one can use a function
supported near this point with a zero there of order $b+1$.
The empty set gives a zero quotient and the test is vacuous.

\subsection{The quotient topology}
For values alone the use of divided differences on the line
is classical, see \cite[\S11]{Gon25}. We give the details
needed for arbitrary multiplicities.

\begin{lemma}\label{lem:quot}
Take a closed bounded interval $I$ with $K$ in its interior.
Let $q_n(f)$ be the infimum of the $C^n(I)$ norm over smooth
representatives of $f+I_\mu$. Then
\[
                         D_n(f)\le q_n(f)\le C_{n,I}D_n(f).
\]
The constant is independent of $K$ and the multiplicities.
In particular the $D_n$ give the quotient topology.
\end{lemma}
\begin{proof}
The first bound follows from the mean value formula.
Write $D=D_n(f)$. We first construct $g\in C^n(I)$
of norm at most $C_{n,I}D$ matching all prescribed derivatives
through order $n$.

Take a finite set of sites and keep
$\min(\mu(x),n+1)$ copies of each. If there are fewer than
$n+1$ entries, ordinary Hermite interpolation on the entire
list works, with the bound by Newton's formula. Otherwise line
up the entries in order. At each site $x$ start from one copy
and grow a contiguous list by adding one adjacent entry at a
time. Choose the smaller of the two \emph{adjacent gaps},
breaking ties to the left, until the length is $n+1$.
The chosen list contains all the copies at $x$. Let $P_x$
be its degree at most $n$ interpolant. Newton's formula bounds
its $C^n(I)$ norm by $C_{n,I}D$.

For distinct sites $x,y$ put $d=|x-y|$. Join neighboring entries
with gap at most $d$. The two sites belong to one component.
If it has fewer than $n+1$ entries, both lists first exhaust
that component, then make identical choices. Otherwise all
the entries of either list have distance at most $(n+1)d$
from both sites. In this case pass from one list to the other
by changing one entry at a time, keeping common occurrences.
For a change from $u$ to $v$ with $n$ common entries $Z$, the
difference of interpolants is, up to sign,
\[
     (f[Z,u]-f[Z,v])\prod_{z\in Z}(t-z).
\]
This follows from Newton's formula, and the combined multiset
in this step is admissible. The coefficient has absolute
value at most $2D$. It is also bounded by
$C_n d\|f\|_{C^{n+1}(I)}$ since it equals
$(u-v)f[Z,u,v]$. Thus on $[x,y]$ (with endpoints in either
order), for $0\le i\le n$,
\[
    |P_x^{(i)}-P_y^{(i)}|
       \le C_n d^{n-i}\min(D,d\|f\|_{C^{n+1}(I)}).
\]
Interpolate between the two polynomials on each successive
gap by a smooth cutoff equal to one near one endpoint and
zero near the other, rescaled to the gap. Differentiating the
difference times the cutoff gives a $C^n(I)$ bound
$C_{n,I}D$ by the first estimate and a $C^{n+1}(I)$ bound
$C_{n,I}\|f\|_{C^{n+1}(I)}$ by the second.
Use the first and last polynomials outside the extreme sites.
For this fixed $f$, all the resulting functions belong to
a fixed bounded subset of $C^{n+1}(I)$.
Its closure in $C^n(I)$ is compact. The finite intersection
property for the closed matching conditions gives $g$.

It remains to justify taking a quotient by the \emph{smooth}
ideal. The difference $u=f-g$ is flat through order $n$
on the closed set $H$ of points of multiplicity greater
than $n$. This includes every accumulation point.
Approximate $u$ in $C^n(I)$ by cutting it to zero within
distance $\delta$ of $H$, without changing it beyond
$3\delta$. Derivatives of order $i$ of the cutoff cost
$O_i(\delta^{-i})$, for instance by mollifying a distance
neighborhood indicator. On this neighborhood
$u^{(i)}=o(\delta^{n-i})$ uniformly by Taylor's theorem and
continuity of $u^{(n)}$. This proves convergence. The product
still vanishes to every prescribed order at the remaining
sites. For each fixed cutoff only finitely many sites remain
outside the zero neighborhood. Approximate by smooth functions
vanishing on a slightly smaller neighborhood, then correct
the finitely many jets by fixed disjoint local Taylor
polynomials times cutoffs. Only derivatives through order
$n$ are needed, so the corrections can be made arbitrarily
small in $C^n$. This proves that $u$ lies in the $C^n(I)$
closure of $I_\mu$ restricted to $I$. If $H$ is empty the
finite correction alone suffices. Subtracting the approximants
from $f$ proves the second bound. Multiplication by a fixed
cutoff equal to one near $K$ and supported inside $I$ gives
the assertion about the quotient topology.
\end{proof}

By \cite[Theorem~2.1]{FJW} every closed ideal in
$C^\infty(\R)$ has property $(\Omega)$. The splitting theorem
of Vogt and Wagner in the form used in \cite[\S1]{FJW} now
gives complementation from $(DN)$ of the quotient.
Conversely, multiplying a section by a fixed compactly
supported cutoff equal to one near $K$ embeds the quotient
into a fixed space of smooth functions of compact support,
which has $(DN)$. By Lemma~\ref{lem:quot} this is precisely
existence of a $b$ in \eqref{eq:dnmu}. We can equivalently
use $D_n\le C D_b^\eta D_h^{1-\eta}$ with one fixed
$\eta>0$ independent of $n$, $0<\eta<1$. Iterating at the
successive higher orders gives any fixed exponent below
one, using the monotonicity of the seminorms.

\section{A root product and a greedy interpolation rule}\label{sec:trim}

For a multiset $S$ put
\[
                   W_S(t)=\prod_{z\in S}(t-z).
\]
Repeated positions must be counted both when roots are removed
and when divided differences are formed. The next lemma is
the reason that the criterion can use only distances.

\begin{lemma}[Deletion and divided differences]\label{lem:trim}
For $|S|=s$, $|L|=j+1$ one has
\begin{equation}\label{eq:trimmain}
 |W_S[L]|\le \binom{s}{j}
       \max_{\substack{m_L(y)>m_S(y)\\T\le S,\ |T|=j}}
                          \prod_{z\in S-T}|y-z|.
\end{equation}
The maximum is zero if the indexing family is empty.
Conversely for any $T\le S$, any $a$ and any smooth $\chi$,
\begin{equation}\label{eq:lowertrim}
                (\chi W_S)[T,a]=\chi(a)\prod_{z\in S-T}(a-z).
\end{equation}
The point $a$ can be a repeated entry of $T$.
\end{lemma}

\begin{proof}
Use the identity
\begin{equation}\label{eq:trimstep}
       ((t-z)Q)[L]=(x-z)Q[L]+Q[L-\{x\}]\qquad (x\in L)
\end{equation}
with the empty divided difference zero. It follows from the
divided difference product rule, or directly by Newton
interpolation starting with $x$. Cancelling the entries of
$T$ successively gives \eqref{eq:lowertrim}.

For \eqref{eq:trimmain} use induction on $s$, starting with
the constant polynomial one. Choose any occurrence $z$ in $S$
and a closest $x$ to $z$ in $L$. In \eqref{eq:trimstep} put
$Q=W_{S-\{z\}}$. In the first term, if $x=z$ there is
nothing to estimate. Otherwise $z$ does not occur in $L$,
so each site $y$ supplied by induction still has
$m_L(y)>m_S(y)$. Use $|x-z|\le |y-z|$ to restore the
factor corresponding to $z$. This costs at most the maximum
in \eqref{eq:trimmain} times $\binom{s-1}{j}$.

The second term is zero for $j=0$. Otherwise include $z$ in
the deletion list. A site $y$ supplied by induction has
$m_{L-\{x\}}(y)>m_{S-\{z\}}(y)$. This implies
$m_L(y)>m_S(y)$ also when $y=z$, since in that case $z$
occurs in $L$ and hence $x=z$. The cost is at most the same
maximum times $\binom{s-1}{j-1}$. Addition proves the lemma.
\end{proof}

In particular for compact $E\subset K$ and admissible $S$,
\begin{equation}\label{eq:Ub}
              D_j(W_S;E)\le 2^s U_j(E,S).
\end{equation}
This estimate does not require that the roots lie in $E$.
For $S$ supported in $E$, \eqref{eq:lowertrim} gives the
reverse bound $U_j(E,S)\le D_j(W_S;E)$. Availability is
essential in this direction. Every measure of smallness on
a finite list of constraints should vanish for a product
already having all the required roots.

\begin{lemma}[Greedy expansion]\label{lem:greedy}
Fix $b$ and compact $E\subset K$. Starting with $S=\varnothing$,
one can interpolate on $E$ by adding available nodes one at a
time. If $g$ is the current residual, the next term is
$c_S W_S$ and
\begin{equation}\label{eq:greedy}
       |c_S|U_b(E,S)\le C_s D_b(f;E),\qquad
       |c_S|\le\|f\|_{C^s(I)},\qquad s=|S|.
\end{equation}
The constants are independent of $f$ and of $E$.
The process stops only when the available nodes in $E$ run
out or a prescribed length is reached.
\end{lemma}

\begin{proof}
At each step take an available node $x$ maximizing $P_b(x,S)$.
The residual is divisible in smooth functions by $W_S$ since
the previous data have already been matched, with their
multiplicities. The Newton coefficient is
\[
              c_S=f[S,x]=g[S,x]=(g/W_S)(x).
\]
In the second equality we used that the interpolant so far has
degree less than $s$. The mean value formula gives the second
bound of \eqref{eq:greedy}. Take a maximizing deletion $T$
for $P_b(x,S)$. By \eqref{eq:lowertrim} and admissibility
of $[T,x]$,
\[
             |c_S|U_b(E,S)=|g[T,x]|\le D_b(g;E).
\]
Thus \eqref{eq:Ub} bounds $D_b(g-c_SW_S;E)$ by
$(1+2^s)D_b(g;E)$. This gives the first bound inductively,
with $C_s=\prod_{i<s}(1+2^i)$. If $U_b(E,S)=0$, the same
argument works without any division by that number.
\end{proof}

The choice in Lemma~\ref{lem:greedy} depends only on the nodes
and their allowed multiplicities. For $b=0$ it is ordinary
maximization of the product of distances to the preceding
points, with ties allowed.

\section{Proof of the deletion test}\label{sec:trimtest}

We use also a version in which the length of $S$ is unrestricted.

\begin{proposition}\label{prop:allS}
For a fixed $b$, \eqref{eq:dnmu} and the test in
Theorem~\ref{thm:trim} are both equivalent to the following
condition. There is a $\gamma\in(0,1)$ such that for every
$n>b$ there exists $H_n>0$ and for every $s\ge0$ there is
a constant $C_{n,s}$ with
\begin{equation}\label{eq:allS}
     P_n(a,S)\le C_{n,s}r^{-H_n}
                    U_b(K\cap B(a,r),S)^\gamma .
\end{equation}
This is required for all admissible $S$ of size $s$, all
available $a$ and $0<r\le1$. The cost $H_n$ is independent
of $s$. If the condition holds for some $\gamma$, it holds
for every $\gamma\in(0,1)$, allowing $H_n$ to change.
\end{proposition}

\subsection{Necessity}
Assume \eqref{eq:dnmu} and choose $n>b$. Use a smooth cutoff
$\chi$ equal to one near $a$ and supported in $B(a,r/2)$,
with derivatives of order $i$ bounded by $C_i r^{-i}$.
Apply \eqref{eq:dnmu} to $\chi W_S$. For $T$ attaining
$P_n(a,S)$ the list $[T,a]$ is admissible in the whole of
$K$, even if $T$ is not supported near $a$. Thus
\eqref{eq:lowertrim} gives
\[
        P_n(a,S)\le D_n(\chi W_S),\qquad
        D_h(\chi W_S)\lesssim_{s,h} r^{-h}.
\]
For the low norm we claim
\begin{equation}\label{eq:cutlow}
 D_b(\chi W_S)\le C_{b,s}r^{-b} U_b(K\cap B(a,r),S).
\end{equation}
In fact for order $i\le b$ we can use $r^{-i}$.
For a list inside $B(a,r)$ use \eqref{eq:Ub} and the
divided difference product rule, in which the two orders
sum to $i$. This rule follows by induction from the
recursion for distinct nodes and then by continuity for
repetitions. A list outside the support gives zero if all
its entries are outside. In the remaining case a list
leaving $B(a,r)$ and meeting the support has diameter at
least $r/2$, so the recursion at the two extremes and
induction on $i$ give the bound as well.

We obtain
\[
            P_n(a,S)^2\le C_{n,s}'r^{-b-h}U_b(K\cap B(a,r),S).
\]
Choose any $m\ge2n$ with $m>b+h$ and then absorb the constants
for $s\le4m$ by decreasing $r_0$. This proves
\eqref{eq:trim}. Applying instead the interpolating inequality
with exponent $\gamma$ proves \eqref{eq:allS} with
$H_n=b\gamma+h(1-\gamma)$, increasing it if necessary.

\subsection{Sufficiency}
Assume first \eqref{eq:trim}, even just for dyadic radii.
Fix $n,m$ and put $l=4m$. Take a representative $f$ with
$\|f\|_{C^{l+n}(I)}\le1$. Let $\delta=D_b(f)$, and for
small $\delta>0$ choose a permitted $r$ with
$r^l\le\delta<2^l r^l$.

Consider an admissible list $Z$ of length at most $n+1$
and diameter at most $r$. Choose any $x_0\in Z$ and put
$E=K\cap B(x_0,2r)$. Apply Lemma~\ref{lem:greedy} on $E$
for $l$ steps or until exhaustion. For every $a$ in $Z$
available for the current $S$, the ball $B(a,r)$ is in
$B(x_0,2r)$. Consequently
\[
 \begin{aligned}
   |c_S|^2 P_n(a,S)^2
     &\le r^{-m}|c_S|^2 U_b(E,S)\\
     &\lesssim_l r^{-m}\delta\lesssim_l r^{3m}.
 \end{aligned}
\]
Use \eqref{eq:trimmain}, taking only sites in $Z$.
Each term of the interpolant has divided difference on $Z$
of size $O_l(r^{3m/2})$.

At exhaustion the residual divided difference is zero.
Otherwise the residual has $l$ zeros counted with
multiplicities in the interval of radius $2r$, and its
$l$th derivative is that of $f$. Applying Rolle's theorem
successively and using the mean value estimate bounds its
derivatives of orders $i\le n$ on the interval by
$(4r)^{l-i}$, for small $r$ with the interval inside $I$.
This bounds the residual divided difference by
$O_l(r^{l-n})$. These arguments also apply to lists made
of one repeated point.

For lists of larger diameter use the recursion at the
extremes, continuing on each sublist until the diameter is
at most $r$. This costs at most $(2/r)^n$. Thus
\[
      D_n(f)\lesssim_{l,n} r^{3m/2-n}\le r^m\le\delta^{1/4}
\]
with the fixed implicit constant on the whole bound. When
$\delta=0$ take arbitrarily small $r$, and for $\delta$
bounded away from zero use the trivial bound.
Rescale and take the infimum over representatives in the high
norm. Lemma~\ref{lem:quot} gives the interpolation inequality
with exponent $1/4$, hence \eqref{eq:dnmu}.

For \eqref{eq:allS} the same argument works with
$l\ge\max\{4n,2(H_n+n+1)/\gamma\}$, $r=\delta^{1/l}$. For every
term we now have
\[
        |c_S|P_n(a,S)
                 \lesssim_{n,l} r^{-H_n}
                       |c_S|^{1-\gamma}\delta^\gamma .
\]
After the recursion the exponent of $\delta$ is at least
$\gamma/2$. The residual is bounded by $O_l(r^{l-2n})$
after recursion. Here $1-2n/l\ge 1/2$. We have proved
Proposition~\ref{prop:allS} and Theorem~\ref{thm:trim}.

\begin{corollary}\label{cor:least}
A bi-H\"older bijection of compact sets on the line which
carries the multiplicities to one another preserves the
set of dominating orders $b$. In particular it preserves
existence of a continuous linear extension for values only.
\end{corollary}
\begin{proof}
Use the two bounds of Corollary~\ref{cor:holder} on distances.
For a target radius $r$ take source radius $(r/C)^{1/\alpha}$
with $C\ge1$. The image of the source ball lies in the
target ball. The target $P_n$ is bounded above by a fixed
multiple of the source $P_n^\alpha$, and the target $U_b$
is bounded below by a fixed multiple of the source
$U_b^\beta$ on that ball. These constants may depend on $s$.
Thus \eqref{eq:allS} transfers with exponent
$\alpha\gamma/\beta$ and the same $H_n$. Apply the inverse
map for the converse.
\end{proof}

\section{How to find the least dominating order}\label{sec:weak}

Put $N(E)=\sum_{x\in E\cap K}\mu(x)$, allowing infinity.
For values only, a necessary annulus condition was given in
\cite[Theorem~4.1]{FJW}. We give a converse with a precise
distinction between the two forms of interpolation. Continue
to assume $K$ compact.

\begin{theorem}[One step of interpolation]\label{thm:weak}
Fix an integer $b\ge0$. The following are equivalent.
\begin{enumerate}
\item There are $A>1$ and $r_0>0$ such that for all $a\in K$,
$0<r<r_0$,
\begin{equation}\label{eq:ann}
 N(B(a,r^A))\ge b+2
     \quad\Longrightarrow\quad
       \exists x\in K\quad r^A\le |x-a|\le r.
\end{equation}
\item For some $0<\eta<1$, $h>b$ and $C>0$ one has
$D_{b+1}\le C D_b^\eta D_h^{1-\eta}$.
\item For every $n>b$ there are $0<\eta_n<1$ and $C_n>0$
such that
\[
                     D_n\le C_n D_b^{\eta_n} D_{n+1}^{1-\eta_n}.
\]
\end{enumerate}
If the ideal is complemented, its least dominating order is
exactly the least $b$ satisfying \eqref{eq:ann}.
\end{theorem}

\begin{proof}
Assume (ii). If the annulus is empty but the inner ball
contains at least $b+2$ entries, take an admissible list of
that length there. Write it as $[S,y]$, with $|S|=b+1$.
Use a cutoff $\chi$ as in \eqref{eq:cutlow}, centered at $a$
and equal to one on $B(a,r/4)$. For small $r$,
\[
   D_{b+1}(\chi W_S)\ge 1,\qquad
   D_b(\chi W_S)\lesssim r^{A-b},\qquad
   D_h(\chi W_S)\lesssim r^{-h}.
\]
Indeed one factor remains after $b$ deletions and its absolute
value is at most $2r^A$ on $K\cap B(a,r)$. The constants are
independent of $a,r$. Taking $A>b+h(1-\eta)/\eta$ gives (i).

For (i) implies (iii) we prove by induction on $n\ge b$ that
if $\|f\|_{C^{n+1}(I)}\le1$ and $D_b(f)\le\delta$ for small
$\delta>0$, then $D_n(f)\lesssim_n\delta^{\eta_n}$ for some
$\eta_n>0$. Start with $\eta_b=1$. Given $n>b$ set
\[
      t_0=\delta^\eps,\qquad t_{i+1}=\tfrac12 t_i^A
                         \quad(0\le i<n).
\]
Here $\eps>0$ will be made small depending on $n,A,\eta_{n-1}$.
In particular $t_n=c_{n,A}\delta^{\eps A^n}$.

For an admissible $L$ of length $n+1$ and diameter at least
$t_n$, the recursion gives
$|f[L]|\lesssim_n\delta^{\eta_{n-1}}/t_n$.
Otherwise, fix $a\in L$. The entries of $L$ are counted in
$N(B(a,t_i^A))$ for every $i<n$. Hence we have $n$ points
in the successive annuli $[2t_{i+1},t_i]$ about $a$.
Together with $a$ these give $n+1$ points separated by at
least $t_n$. Interpolate $f$ there by a polynomial $Q$ of
degree at most $n$. Lagrange's formula gives
$|Q^{(n)}|\lesssim_n\delta t_n^{-n}$.
On the interval of radius $t_0$ about $a$ the $n$th
derivative of $f-Q$ has a zero by Rolle's theorem and its
derivative is bounded by one. Thus
\[
        |f[L]|\lesssim_n\delta t_n^{-n}+t_0 .
\]
Choose $\eps A^n<\min(\eta_{n-1},1/n)$. Both estimates give
positive powers and the induction follows. Rescaling and
taking the infimum as in Section~\ref{sec:trimtest} prove
(iii). The implication from (iii) to (ii) is immediate.

Finally, if $D_k$ is already dominating and $b<k$ satisfies
(i), apply (iii) at $k$ and substitute in \eqref{eq:dnmu}
with base order $k$. This gives a fixed positive exponent
of $D_b$ for all higher orders. The intervening orders are
bounded by $D_k$. Thus $D_b$ is dominating. The other direction
follows from (ii).
\end{proof}

One consequence of the proof is that the loss of uniformity
in the exponent in (iii) is the only possible obstruction once
(ii) holds. Section~\ref{sec:sequences} gives a compact set
where (i) holds for $b=0$ but there is no dominating order.

\section{Replacing isolated points by clusters}\label{sec:clouds}

\subsection{Uniformly bounded clusters}
A bounded number of nearly coincident conditions can affect
the least dominating order. They are much less consequential
for existence of a dominating order.

\begin{theorem}\label{thm:clusters}
Let $K,\widetilde K$ be compact subsets of the line and let
$\pi\colon\widetilde K\to K$ be onto. Assume that each
accumulation point of $K$ has a single preimage, and that
over each isolated point the sum of the prescribed
multiplicities in $\widetilde K$ is at most $L<\infty$.
As before, multiplicities at accumulation points are infinite.
Suppose for $\pi(u)\ne\pi(v)$ that
\begin{equation}\label{eq:cluster}
 c|\pi(u)-\pi(v)|^\beta\le |u-v|
                  \le C|\pi(u)-\pi(v)|^\alpha ,
          \qquad c,C>0,\quad 0<\alpha\le1\le\beta .
\end{equation}
Then the ideal for the prescribed multiplicities on
$\widetilde K$ is complemented if and only if smooth
restrictions by values on $K$ admit a continuous linear
extension. There is no lower bound on spacings within a fiber.
\end{theorem}

\begin{proof}
Take both diameters at most one, $c\le1\le C$ and $L$ a
positive integer. A point over an accumulation point is
itself an accumulation point by the upper bound in
\eqref{eq:cluster}. On $K$ use the multiplicity for values
only. We transfer \eqref{eq:allS} in each direction.

Suppose first it holds on $K$ with $b,\gamma$.
Set $B=L(b+1)-1$. For a multiset $\widetilde S$ of size
$s$ on $\widetilde K$ and an available anchor $u$ write
$a=\pi(u)$. Form $S$ by projecting, retaining repetitions
at accumulation points but retaining just one root at each
occupied isolated point. If $a$ is isolated discard its
root as well. Then $a$ is available. For $n>B$,
\[
              P_n(u,\widetilde S)
                \le C^s P_n(a,S)^\alpha .
\]
Indeed keep just one representative of each retained
occurrence and use the upper distance estimate. The estimate
also holds for identical points.

Apply \eqref{eq:allS} at $a$ with radius $(r/C)^{1/\alpha}$.
For the maximizing witness $y$ take its preimage $v$ if $y$
is an accumulation point, take $u$ if $y=a$, and otherwise
take any point above $y$. In the last case the fiber contains
no roots. In all cases $v$ is available in $B(u,r)$. A
deletion of at most $b$ occurrences at $y$ can be lifted by
deleting the entire corresponding groups of roots and, if
$a$ is isolated, the at most $L-1$ roots over $a$. Thus
\[
             P_B(v,\widetilde S)
                   \ge c^s P_b(y,S)^{L\beta}.
\]
Each remaining group has at most $L$ members. If $y$ is
itself a remaining root, the right side is zero. These
two estimates give \eqref{eq:allS} upstairs with exponent
$\alpha\gamma/(L\beta)$. The bounds on the sizes of the lists
can enter the multiplicative constants but do not affect the
power of $r$.

Conversely suppose \eqref{eq:allS} holds on $\widetilde K$
with $b,\gamma$. Take $S$ on $K$ of size $s$ and available
$a$. Lift every isolated root to its \emph{entire} fiber
with full multiplicities, and lift every other occurrence
to its unique preimage. Take any $u$ above $a$. For $n>b$
the resulting list has size at most $Ls$, and
\[
      P_{Ln}(u,\widetilde S)\ge c^{Ls} P_n(a,S)^{L\beta}.
\]
Use \eqref{eq:allS} upstairs with order $Ln$ and radius
$cr^\beta$. For any available witness $v$ there, $y=\pi(v)$
is available in $B(a,r)$. No isolated root of $S$ can lie
under $v$. Retaining one representative for each occurrence
of $S$ gives
\[
                 P_b(v,\widetilde S)\le C^{Ls}P_b(y,S)^\alpha .
\]
This proves \eqref{eq:allS} downstairs with exponent
$\alpha\gamma/(L\beta)$.
\end{proof}

\subsection{All closed ideals of the line}
Here and below local boundedness on the isolated points means
boundedness over all such points in each compact interval,
including intervals containing accumulation points.

\begin{corollary}\label{cor:ideals}
A closed ideal in $C^\infty(\R)$ is complemented if and only
if the following two conditions hold.
\begin{enumerate}
\item Smooth restrictions by values on its zero set admit a
continuous linear extension.
\item The multiplicities at the isolated points of the zero
set are locally bounded.
\end{enumerate}
A distance test in (i) is obtained by adjoining two intervals
as below and using Theorem~\ref{thm:trim} for values only.
\end{corollary}
\begin{proof}
For a compact zero set use Theorem~\ref{thm:clusters} with
$\pi$ the identity. Necessity of the bound on multiplicities
follows from \eqref{eq:dnmu}.

For a general closed zero set $K$ choose arbitrarily large
$R>1$ so that neither $R$ nor $-R$ is an isolated point of
$K$. This avoids only countably many radii. Put
\[
   J_R=[-R-1,-R]\cup[R,R+1],\qquad
   K_R=(K\cap[-R,R])\cup J_R .
\]
Use infinite multiplicity on $J_R$. We claim that the
quotient by $I_\mu$ has a continuous linear section if and
only if the compact problems have sections along an unbounded
sequence of such radii.

Given a section on $K$, let $P$ be its composition with the
quotient map, acting on smooth functions. First extend the
jets of $f$ on $J_R$ by a continuous linear operator, obtaining
$g$. Such an operator exists by Corollary~\ref{cor:balls}.
The function $u$ equal to $f-g$ inside $(-R,R)$ and zero
elsewhere is smooth since all its derivatives vanish at the
endpoints. Its data on $K$ depend only on the prescribed
data of $f$ on $K_R$. Apply $P$ to $u$. At either endpoint
in $K$ the result is flat, so it can be set equal to zero
beyond that endpoint. At an endpoint outside $K$ cut it to
zero smoothly within the gap, on the inside of the endpoint.
These are continuous linear operations on the indicated
subspaces. The resulting function plus $g$ gives the desired
section on $K_R$ by the quotient topology.

In the reverse direction, split $f$ by a smooth locally finite
partition of unity of compact supports. For each piece choose
$R$ so large that its support lies in $(-R,R)$. Apply the
compact section to the data of the piece, then localize again
inside $(-R,R)$ by a cutoff equal to one near its support.
Choose the enlarged supports locally finite. Since the
prescribed conditions form an ideal, the sum matches the
data on $K$, annihilates $I_\mu$ and is continuous. This
proves the claim. It applies also to values only, since the
added intervals consist of accumulation points. The compact
result gives the corollary.
\end{proof}

\subsection{A sequence criterion}\label{sec:sequences}
We apply the test to clusters on a sequence of scales.
For isolated points without clustering compare
\cite[Proposition~4.4 and Examples 4.6--4.7]{FJW}.
Let $x_j$ be real, $j\ge1$, and put
\[
   |x_j|=\rho_j=e^{-q_j},\qquad
   1>\rho_1>0,\qquad 0<\rho_{j+1}\le c\rho_j,\qquad 0<c<1 .
\]
Both signs may occur. The criterion uses a window of fixed
length before $k$, chosen before $k$ tends to infinity.

\begin{corollary}\label{cor:seq}
Smooth restrictions by values on $K=\{0\}\cup\{x_j:j\ge1\}$
admit a continuous linear extension if and only if
\begin{equation}\label{eq:back}
     \lim_{h\to\infty}\liminf_{k\to\infty}
                  \frac{q_{k-1}+\cdots+q_{k-h}}{q_k}
                                  =+\infty .
\end{equation}
The same criterion works if every $x_j$ is replaced by a
nonempty finite set at absolute distances in
$[\rho_j,C\rho_j]$ from zero, $1\le C<1/c$, with uniformly
bounded total multiplicity per set.
\end{corollary}
\begin{proof}
The last assertion follows from Theorem~\ref{thm:clusters}
since distances between different groups are comparable to
the larger of their scales. Scaling the whole set adds only
a constant to the $q_j$, so assume diameter at most one.

For necessity take \eqref{eq:allS} with $\gamma=1/2$ and
$n>b$. For $i=k-h\ge1$ take $a=0$, $r=\rho_i$ and as roots
the $h$ points $x_i,\ldots,x_{k-1}$ and $n$ copies of zero.
Writing $Q=\sum_{\ell=i}^{k-1}q_\ell$, we have
\[
 P_n(0,S)=e^{-Q},\qquad
 U_b(K\cap B(0,r),S)\le 2^h e^{-Q-(n-b)q_k}.
\]
Indeed an available point in the ball has modulus at most
$\rho_k$. Each earlier factor is bounded by $2\rho_\ell$
and the $n$ other factors by $\rho_k$, so deletion costs at
most $\rho_k^{-b}$ in the product of these bounds. Hence
\[
  (n-b)q_k\le Q+2H_n q_i+O_{n,h}(1)
            \le (1+2H_n/h)Q+O_{n,h}(1).
\]
Take $k\to\infty$ first, then $h\to\infty$, then let $n$
increase.

Conversely assume \eqref{eq:back}. In particular $q_j/q_{j-1}$
is bounded for $j\ge2$, since the preceding sum is at most
$h q_{j-1}$. We prove \eqref{eq:allS} with $b=0$ and
$\gamma=1/2$. Fix $n\ge1$ and choose $h$ such that
\[
              \sum_{\ell=k-h}^{k-1}q_\ell\ge2n q_k
                     \quad\text{for all sufficiently large }k .
\]
Fix $S$ of size $s$ and available $a$. If $|a|\ge r/2$,
all distances from $a$ to roots are at least $(1-c)r/2$.
Thus $P_0(a,S)\ge((1-c)r/2)^n P_n(a,S)$.

Otherwise let $j$ be the first index with $\rho_j\le r/2$.
Let $k\ge j$ be the first index with $y=x_k$ available.
It exists since $S$ is finite. Then $y\in B(a,r)$ and
$|a|\le\rho_k$. For every root $z$,
\[
       |y-z|\ge (1-c)\max(\rho_k,|z|)
          \ge \tfrac{1-c}{2}\max(\rho_k,|a-z|).
\]
Keeping a maximizing product for $P_n(a,S)$ and using the
bound by a multiple of $\rho_k$ from below on the deleted
factors yields
\begin{equation}\label{eq:seqdet}
                     P_0(y,S)\ge ((1-c)/2)^s \rho_k^n P_n(a,S).
\end{equation}
If $k-j\ge h$ and $k$ is sufficiently large, the preceding
$h$ points are all roots. Since each has distance at most
$2\rho_\ell$ from $a$ and at most $n$ can be deleted,
\[
  P_n(a,S)\le 2^h\exp\left(-\sum_{\ell=k-h}^{k-1}q_\ell+nq_k\right)
                 \le 2^h\rho_k^n .
\]
In every other case $q_k\le C_n(1+\log(1/r))$, by the
bounded successive ratios and the choice of $j$.
Together with \eqref{eq:seqdet} and $P_n\le1$ these estimates
give \eqref{eq:allS}. The power of $1/r$ is independent of $s$.
\end{proof}

For $q_j=2^j$ the sum in \eqref{eq:back} divided by $q_k$
is less than one. Yet \eqref{eq:ann} holds with $b=0$.
At zero a point of modulus between $r^2$ and $r$ is always
available for small $r$. At a nonzero site $a$ with a second
point within $r^A$, one has $|a|\le r^A/(1-c)$, so one can
use the same observation at zero with radius $r/2$ and
$A>2$. This separates the weak and uniform conditions.

Finally every integer $b\ge0$ occurs as the least dominating
order for a complemented values problem. Take $b+1$ distinct
points near $2^{-j}$ in $[2^{-j},2^{-j}+e^{-j^2}]$ for each
large $j$ and add zero. Condition \eqref{eq:back} holds and
Theorem~\ref{thm:clusters} gives order at most $b$, using
order zero downstairs. For $b>0$ and $r=2^{-j-3}$ the entire
cluster lies within $r^A$ of any one of its points for each
fixed $A>1$ and large $j$, with no other points within $r$.
Thus \eqref{eq:ann} fails at order $b-1$.

\section{Specified values with arbitrary additional derivatives}\label{sec:skips}

Complementability need not behave monotonically under inclusion
of closed subspaces. Here there is a useful implication for
every intermediate subspace, as well as a converse for local
constraints. For $L\ge1$ and compact $K\subset\R$ write
\[
      J_L(K)=\{f:f^{(i)}|_K=0\quad (0\le i<L)\}
                 \ \subset C^\infty(\R).
\]
Thus $J_1(K)$ is the values ideal. At the accumulation points
all members of $J_1(K)$ are flat.

\begin{theorem}[Skipping derivatives]\label{thm:skips}
Suppose $J_L(K)\subset J\subset J_1(K)$, with $J$ a closed
linear subspace.
\begin{enumerate}
\item If $J$ is complemented then $J_1(K)$ is complemented.
\item Suppose $J_1(K)$ is complemented. If $J$ is given by
the value conditions together with arbitrary homogeneous
linear equations on $(f'(x),\ldots,f^{(L-1)}(x))$ separately
at each $x\in K$, then $J$ is complemented.
\end{enumerate}
The coefficients, the number of equations and the choice of
orders in (ii) may vary from point to point.
\end{theorem}

For example one may specify first derivatives at some points
and third derivatives at others without imposing any second
derivatives. We will remove the a priori bound on orders in
Corollary~\ref{cor:skipclosed}. Part (i) allows equations
coupling different points.

\subsection{Moving several roots to one center}

\begin{lemma}\label{lem:swing}
Let $T,V$ be multisets of sizes $j,v$ with all entries of
$T$ at distance at most $\theta u$ from $a$ and all entries
of $V$ at distance at least $u>0$ from $a$, where
$0\le\theta\le1$. For $Q_j(t)=(t-a)^j W_V(t)$ one has
\[
   \big|Q_j[T,a]-W_V(a)\big|
            \le \left(\binom{j+v}{j}-1\right)2^v\theta |W_V(a)|.
\]
\end{lemma}
\begin{proof}
The assertion is exact for $j=0$. In the induction step, pick
$x\in T$. By \eqref{eq:trimstep},
\[
       Q_j[T,a]=(x-a)Q_{j-1}[T,a]+Q_{j-1}[T-\{x\},a].
\]
Apply \eqref{eq:trimmain} to the first divided difference on
the right. For any of its possible sites $y$, majorize each
factor $|y-z|$ by $2\max(u,|a-z|)$. Before the factors of
two are inserted, the product of these bounds for the
$j-1+v$ roots is $u^{j-1}|W_V(a)|$. Deleting $j$ of them
costs at most $u^{-j}$ and at most $v$ factors of two remain.
If there are too few roots, the difference is zero.
Consequently the first term on the right is bounded by
$\binom{j-1+v}{j}2^v\theta|W_V(a)|$. Now apply induction
to the second term and use Pascal's identity.
\end{proof}

\subsection{Proof of (i). Concentrating the near roots}
Scale to $\diam K\le1$. Denote by $q_i^J$ the quotient seminorm
defined using $\|\cdot\|_{C^i(I)}$ on a fixed interval containing
$K$ in its interior. Use $D_i^1,D_i^L$ for the divided difference
norms for $J_1(K),J_L(K)$ respectively. By Lemma~\ref{lem:quot},
\[
               D_i^1\le q_i^J\le C_i D_i^L .
\]
The $q_i^J$ define the quotient topology, again by a fixed cutoff.
A section gives $(DN)$ of this quotient as in
Section~\ref{sec:ideals}. Thus there is $b\ge0$ such that
for each $j\ge b$ and each $0<\eta<1$ there are $h,C$ with
\begin{equation}\label{eq:between}
       D_j^1(f)\le C D_b^L(f)^\eta\|f\|_{C^h(I)}^{1-\eta}.
\end{equation}
The fixed low quotient order here is $b$. We can use any
dominating order of the intermediate quotient.

We prove \eqref{eq:allS} for values with base order $B=b$.
Fix $n>B$. Given a list $S$ admissible for values, of size $s$,
and an available anchor $a$, put its distances from $a$ in
nondecreasing order $d_1,\ldots,d_s$. Set $d_i=1$ for $i>s$.
Write
\[
       P_i=\prod_{\ell>i}d_\ell,\quad D=P_n,\quad
       U=U_B(K\cap B(a,r),S).
\]
Assume $D>0$, as otherwise there is nothing to show. Choose
$\eta$ so that $e=L(1/\eta-1)=1/(2n)$. We first show that
there exist $H=H_n\ge1$ and $0<\theta=\theta_{n,s}<1/4$
such that for $B<j\le\min(2n,s)$,
\begin{equation}\label{eq:gapbound}
    d_j\le r/4,\quad d_j\le\theta d_{j+1},\quad d_{j+1}>0
    \quad\Longrightarrow\quad
    P_j^{L+e}\le C_{n,s}r^{-H}\big(U+d_jP_j^L\big).
\end{equation}
The constants may depend on the fixed set, $L$ and the
interpolation estimates. The independence of $H$ from $s$
is essential.

Write $S=T+R$ with $T$ the first $j$ entries. Take
$\chi$ as in \eqref{eq:cutlow}, equal to one on $B(a,r/4)$,
and test \eqref{eq:between} on
\[
                   f(t)=\chi(t)(t-a)^j W_R(t)^L .
\]
First,
\begin{equation}\label{eq:gaplower}
                  D_j^1(f)\ge |f[T,a]|\ge \tfrac12 P_j^L .
\end{equation}
The list $[T,a]$ is admissible for values. Apply Lemma~\ref{lem:swing}
with $V$ consisting of $L$ copies of $R$ and $u=d_{j+1}$.
Taking $\theta$ small makes the relative error at most $1/2$
for every relevant $j$. This includes $d_j=0$.

To bound $D_b^L$, use the roots consisting of $j$ copies of
$a$ and $L$ copies of each occurrence in $R$. The upper
bound in Lemma~\ref{lem:trim} and the cutoff argument
\eqref{eq:cutlow} apply even when this list exceeds the allowed
multiplicity at $a$. In fact only points at which the number
of roots is strictly below the allowed multiplicity can
contribute. Consider such a point $x\in K\cap B(a,r)$.
If $|x-a|\le2d_j$, the distance product after at most $b$
deletions is bounded by
\[
       C_{n,s} d_j^{j-b} P_j^L \le C_{n,s}d_j P_j^L .
\]
Indeed, majorize the central distances by $2d_j$ and those
to the far roots by three times the respective distances
from $a$. The smallest of all these bounds is $2d_j$, so
it suffices to remove $b$ of the $j$ central bounds. Here
$j>b$, including when $d_j=0$.

If $|x-a|>2d_j$, the $j$ copies of $a$ may be replaced by
the entries of $T$ at a cost at most $2^j$. Dropping extra
copies in $R$ only increases the product since distances are
at most one. A deletion affecting a retained copy can be
charged to the corresponding entry of $S$. Moreover $x$ is
available for $S$. Indeed it is outside $T$, and an isolated
point of $R$ already has $L$ roots in the test polynomial.
This bounds the product by $2^j U$. We have proved
\[
   D_b^L(f)\le C_{n,s}r^{-b}\big(U+d_jP_j^L\big).
\]
Finally $\|f\|_{C^h(I)}\le C_{n,s,h}r^{-h}$. Using
\eqref{eq:gaplower} in \eqref{eq:between} and raising to
$1/\eta$ proves \eqref{eq:gapbound}, with $H$ chosen for
the finitely many $j$ before $s$ is specified.

\subsection{Selecting the last gap}
Put $A=C_{n,s}r^{-H}$, taking $C_{n,s}$ large enough that
$A\ge 2/r$ for $0<r\le1$. Choose the two scales
\[
               z=\frac{\theta^{2n}D^{1/n}}{2A},
                    \qquad t=\frac{z}{2A} .
\]
Since $D\le d_{2n+1}^n$, we have $d_{2n+1}\ge t$. Consider
the indices
\[
         B<i\le2n,\qquad d_i<\theta^{2n+1-i}t .
\]
Take $j$ to be the last such index, or $B$ if there is none.
Then $d_{j+1}\ge\theta^{2n-j}t>0$. The choice of scales gives
\begin{equation}\label{eq:gapprice}
          P_j\ge (\theta^{2n}t)^n D=z^{2n}.
\end{equation}
Indeed for $j<n$ all intervening $n-j$ distances are at
least $\theta^{2n}t$. For $j\ge n$ use $P_j\ge D$.

If $j=B$, we have $U\ge P_B\ge z^{2n}$ by using the
anchor itself. Otherwise $j\le s$, $d_j<t\le r/4$ and
$d_j\le\theta d_{j+1}$. By \eqref{eq:gapprice},
$P_j^e\ge z$, so \eqref{eq:gapbound} gives
\[
      P_j^L z\le A U+A d_jP_j^L
                 \le A U+\tfrac12 zP_j^L .
\]
In either case, since $0<z\le1$,
\[
                    z^{2n(L+1)}\le 2A U .
\]
Substituting $z$ yields
\[
     U\ \ge\
       \theta^{4n^2(L+1)}(2A)^{-2n(L+1)-1}D^{2L+2}.
\]
This is \eqref{eq:allS} with a fixed positive exponent and
with the power of $1/r$ independent of $s$. Part (i) is proved.

\subsection{Rapid decay beside an isolated point}

Suppose now that $J_1(K)$ is complemented. Let $b$ be any
dominating order for values. We can assume $K$ infinite, since
every intermediate subspace for a finite $K$ has finite
codimension. Define for $a\in K$
\[
     \rho(a)=\inf\{t>0:\#(K\cap B(a,t))\ge b+2\}.
\]
This function is $1$-Lipschitz by inclusion of balls. It is
positive at isolated points and zero at all other points.
Take the interval $I$ large enough to contain all balls below.

\begin{lemma}\label{lem:rapid}
For every $k,N\ge0$ there are $h$ and $C$ such that for
all isolated $a$ and $f\in J_1(K)$,
\begin{equation}\label{eq:rapid}
      \|f\|_{C^k(B(a,\rho(a)))}\le
                  C\rho(a)^N\|f\|_{C^h(I)} .
\end{equation}
\end{lemma}
\begin{proof}
Write $\rho=\rho(a)$ and assume it is small, as suffices.
Use \eqref{eq:allS} at $n=b+1$ with $\gamma$ so close to one
that $1/(2(1-\gamma))>N+k$. Choose $0<\eps<1$ with
$\eps H_n<1/2$ and put $r=\rho^\eps$. Fix an integer
$l>b+1+k$ with $\eps(l-k)>N$. If there are at least $l$
other points of $K$ in $B(a,r)$, the result follows from
repeated Rolle estimates, gaining $(2r)^{l-k}$ up to a
constant.

Otherwise take $S$ to be all points of $K\cap B(a,r/2)$
other than $a$, once each. All are isolated by finiteness
in the larger ball. There are at least $b+1$ of them since
$r/2>\rho$ for small $\rho$. Use radius $r/2$ in the test.
Only $a$ remains available and the $(b+1)$st shortest
distance is exactly $\rho$. Hence
\[
       P_b(a,S)/\rho=P_{b+1}(a,S)
                \lesssim r^{-H_n}P_b(a,S)^\gamma,\qquad
       P_b(a,S)\lesssim \rho^{N+k}.
\]

Write $f=W_S g$. Successive divisions by $t-z$ at zeros give
$\|g\|_{C^k(I)}\le C_{k,l}\|f\|_{C^{k+l}(I)}$, by integrating
the derivative on each segment from $z$ to $t$. For
$|t-a|\le\rho$, each of the first $b$ distances is at most
$2\rho$, and each remaining distance is at most twice its
value at $a$. Deleting at most $k$ factors from the latter
product of bounds costs at most $\rho^{-k}$. Therefore the
$C^k$ norm of $W_S$ on the ball is at most
$C_{k,l}\rho^{-k}P_b(a,S)$. This proves the lemma.
\end{proof}

\subsection{Proof of (ii). Independent finite problems}
Join two distinct isolated points $a,a'$ by an edge if
\[
       |a-a'|<c\max(\rho(a),\rho(a')), \qquad
                             c=\frac{1}{100(b+2)} .
\]
Along an edge the ratio of the two radii is between $1-c$
and $1/(1-c)$. A connected component has at most $b+1$
points. Otherwise take a connected group of $b+2$ points
and let $d$ be the least radius in the group. Every radius
there is at most $(1-c)^{-b-1}d\le2d$. Its diameter is at
most $2c(b+1)d<d$, contrary to the definition at a point
of least radius. For a component $G$ put $d_G=\min_G\rho$.
The same argument gives $\diam G<d_G/8$. The components
are consecutive in the order on $K$, since any site strictly
between the ends of an edge would be adjacent to the end
of larger radius, and cannot be an accumulation point by
the Lipschitz bound. Distances to other components are at
least $c\max(d_G,d_{G'})$, and distances to accumulation
points are at least $d_G$.

Choose smooth cutoffs $\chi_G$ equal to one on a neighborhood
of the convex hull of $G$, supported within distance $cd_G/4$
of it, with derivatives of order $i$ bounded by $C_i d_G^{-i}$.
The supports are disjoint. For $f\in J_1(K)$ form the Hermite
polynomial $H_G$ of degree less than $L\#G$ matching $f$
through order $L-1$ at the points of $G$. Endow this polynomial
space with the ordinary Euclidean norm of the coefficients
in powers of the unscaled variable. By Newton's formula and
Lemma~\ref{lem:rapid}, for each $N$ there is $h_N$ such that
\[
                  \|H_G\|_{\rm coeff}
                    \le C_N d_G^N\|f\|_{C^{h_N}(I)} .
\]
Indeed the degree bound is uniform and the entire hull lies
in the ball of radius $d_G$ at a point attaining $d_G$.

Project $H_G$ orthogonally onto the orthogonal complement of
the polynomials satisfying all the zero equations of $J$
on $G$, \emph{including} the values. Denote the projected
polynomial by $Q_G$. It has the same readings as $H_G$ and
the same upper norm bound, irrespective of conditioning or
linear dependence of the equations. Thus
\[
                f\longmapsto \sum_G\chi_G Q_G
\]
is continuous and linear into $J_1(K)$. For convergence in
each $C^i$ norm take $N>i$ and use disjoint supports together
with finiteness of the number of components with $d_G$
above any positive threshold. Every derivative of the sum
vanishes at accumulation points. The map preserves every
reading and vanishes on $J$, so it is a projection with
kernel $J$ on $J_1(K)$. Since $J_1(K)$ is complemented,
so is $J$. This proves Theorem~\ref{thm:skips}.

\subsection{Unbounded orders and arbitrary closed value sets}

\begin{corollary}\label{cor:skipclosed}
Let $K\subset\R$ be closed and $F_m\subset K$ closed for
$m\ge1$. Prescribe vanishing of the values on $K$ and of
$f^{(m)}$ on $F_m$. The resulting subspace is complemented
if and only if smooth restrictions by values on $K$ admit
a continuous linear extension and the following condition
holds. In each compact interval, the orders $m$ occurring
at isolated points of $K$ have a common finite bound.
\end{corollary}
\begin{proof}
If the orders are unbounded there are pairs $(x_i,m_i)$
in a fixed compact interval with $x_i$ isolated and $m_i$
strictly increasing. Consider the closed space of functions
satisfying all the zero conditions except those at the
selected pairs. Evaluation of the selected derivatives maps
this space onto the product of countably many lines. Indeed
each coordinate can be set independently by a Taylor monomial
at $x_i$ times a cutoff supported where $x_i$ is the only
site, with the norm through order $m_i-1$ made at most
$2^{-i}$ by shrinking the support. This works even with
repeated $x_i$. The sum converges smoothly.

If the original kernel were complemented, the restriction of
a projection with that kernel to the closed space just used
would induce a continuous linear right inverse on the product,
by the open mapping theorem. On an interval containing all
$x_i$ in its interior, its supremum norm would be controlled
by only finitely many coordinates. This contradicts the
remaining derivative evaluations.

With locally bounded orders on isolated points the compact
case follows from Theorem~\ref{thm:skips}, since accumulation
points require nothing beyond values. For localization as in
Corollary~\ref{cor:ideals}, choose the two endpoints $\pm R$
away from the boundary of $K$. Such radii are dense, since
$\partial K$ is nowhere dense. Near these endpoints $K$ is
either absent or fills a neighborhood. The truncation argument
therefore applies, including to the extra derivative equations.
For the converse, choose nested radii tending to infinity
and smooth cutoffs equal to one inside the corresponding
intervals and zero outside slightly larger intervals, with
transition regions entirely inside the interior or exterior
of $K$. Differences of successive cutoffs, with the first
cutoff, form a locally finite partition. They preserve the
kernel under multiplication. Indeed at isolated sites they
are locally constant and at accumulation sites kernel elements
are flat. The final localizations of the extensions can be
chosen in the same way, using slightly wider shells. This
proves the assertion.
\end{proof}

All these results also apply after shifting the orders by a
common nonnegative integer $m_0$ when there are no earlier
constraints. The map $f\mapsto f^{(m_0)}$ is a split
surjection by repeated integration, so complementability
is unchanged by passage to the inverse image.

\section{The order needed when derivatives are skipped}\label{sec:order}

The preceding proof also measures the price of skipping orders.
We give an exact test using polynomial spaces of bounded dimension.
Throughout this section $K$ is infinite and compact, $J_1(K)$ is
complemented, and $J$ is defined by the pointwise conditions
of Theorem~\ref{thm:skips}(ii). Use the least dominating order
$b$ for values, and the components $G$ and numbers $d_G$ from
the proof of that theorem.

Write $\mathcal H_G=\Pn_{L\#G-1}(\R)$. For a smooth $f$ let
$Q_G(f)$ be the polynomial of smallest coefficient norm in
$\mathcal H_G$ with the prescribed readings of $f$ on $G$,
including values. This is exactly the orthogonal projection
used in that proof. In $D_k^L(P;G)$ use the full multiplicity
$L$ at each point of the finite set $G$, even when some of
these derivatives are not specified.

\begin{theorem}\label{thm:order}
The quotient seminorm $q_k^J$ is dominating if and only if
$k\ge b$ and for some $C,H\ge1$,
\begin{equation}\label{eq:order}
       \|Q_G(P)\|_{\rm coeff}
              \le C d_G^{-H} D_k^L(P;G)
                  \qquad(G\text{ any component},\ P\in\mathcal H_G).
\end{equation}
In particular the least dominating order belongs to
$[b,L(b+1)-1]$. Both bounds can be attained.
\end{theorem}
\begin{proof}
Write $m=L(b+1)-1$. The lower bound $k\ge b$ for a
dominating order follows from part (i) of
Theorem~\ref{thm:skips} with that order as the low order in
\eqref{eq:between}. For any smooth $u$, interpolation and
orthogonal projection give, uniformly in $G$,
\begin{equation}\label{eq:finiteprice}
    \|Q_G(u)\|_{\rm coeff}\lesssim D_m^L(u;G)\le \|u\|_{C^m(I)} .
\end{equation}
In particular \eqref{eq:order} holds automatically at $m$.

For necessity take $P\in\mathcal H_G$ and write
$Q=Q_G(P)$. Normalize $\|Q\|_{\rm coeff}=1$ if it is nonzero.
The functions $\chi_G Q$ and $\chi_G P$ have the same
readings everywhere. By \eqref{eq:finiteprice} applied to
each representative, $q_m^J(\chi_G Q)\gtrsim 1$. On the
other hand
\[
    q_h^J(\chi_G Q)\lesssim_h d_G^{-h},\qquad
    q_k^J(\chi_G Q)\lesssim_k d_G^{-k}D_k^L(P;G).
\]
For the second inequality, before applying $\chi_G$, replace
$P$ by a smooth representative with the same full list up
to order $L-1$ on $G$ and use Lemma~\ref{lem:quot} on that
finite set. Interpolation with base order $k$ gives
\eqref{eq:order}, also when $k\ge m$ by monotonicity.

Conversely let $k\ge b$ and suppose \eqref{eq:order} holds.
Let $V$ be a continuous linear extension by values on $K$.
For a desired output order $p$ and a representative $f$ put
$\delta=q_k^J(f)$. We will normalize $\|f\|_{C^h(I)}\le1$,
choosing $h$ sufficiently large depending on $p$. In
particular $0\le\delta\le1$. Write $v=V(f|_K)$ and $g=f-v$.
For each finite order $u$ needed below,
\[
        \|v\|_{C^u(I)}\lesssim_u \delta^{1/2}.
\]
Indeed the left side is bounded by some $D_i^1(f)$ by
continuity, and $D_b^1(f)\le\delta$. Apply domination for
values and enlarge $h$. Thus $q_k^J(g)\lesssim\delta^{1/2}$.

For each smooth representative of $g$ modulo $J$, take its
full Hermite polynomial on $G$ and apply \eqref{eq:order}.
All resulting $Q_G$ agree. If $k$ exceeds the interpolation
degree, higher divided differences on the prescribed finite
list do not occur. Taking the infimum yields
\[
             \|Q_G(g)\|_{\rm coeff}
                    \lesssim d_G^{-H}\delta^{1/2}.
\]
Since $g\in J_1(K)$ we also have
$\|Q_G(g)\|_{\rm coeff}\lesssim d_G^N$ by Lemma~\ref{lem:rapid}
for $N\ge 2p+H$, choosing $h$ large enough.
The geometric mean gives a bound by $C d_G^p\delta^{1/4}$.
Hence the representative $v+\sum_G\chi_G Q_G(g)$ has $C^p(I)$
norm at most $C_p\delta^{1/4}$. Rescale and take the infimum
in the high norm. The exponent is independent of $p$,
proving domination.

For sharpness use the clusters at the end of
Section~\ref{sec:sequences}. With only values the lower
bound holds with equality. With all derivatives through
order $L-1$ at the isolated sites, apply \eqref{eq:ann}
counting multiplicities. It rules out every order below
$L(b+1)-1$.
\end{proof}

\subsection{A change of least order under a differentiable map}
\begin{example}\label{ex:skips}
There are two compact sets related by a bi-Lipschitz $C^1$
diffeomorphism of the line, with the same derivative labels at
corresponding points, for which the least dominating orders
are four and three.
\end{example}
\begin{proof}
For all sufficiently large $j$ put $a=2^{-j}$, $w=e^{-j^2}$,
and take the triples
\[
                   G=\{a-w,a,a+(1+\lambda)w\}
\]
together with the accumulation point zero. Require values at
all sites and second derivatives at the centers $a$ and
at zero. Compare $\lambda=0$ and $\lambda=2^{-j}$.
The values problem has extension and least order $b=2$ in
both cases, by Corollary~\ref{cor:seq},
Theorem~\ref{thm:clusters} and \eqref{eq:ann}. Indeed
the different triples are separated at the larger of their
two dyadic scales, and each triple has diameter $O(w)$.
Thus the components above are precisely the triples and
$d_G$ is comparable to $a$.

Use $L=3$, write $u=t-a$ and
$W=(u+w)u(u-(1+\lambda)w)$. For $P\in\mathcal H_G$ let $H_2$
interpolate its values in degree at most two. Newton's
expansion beginning with $G$ and then two more copies of $a$
gives
\[
 P=H_2+W(A+B u)+Wu^2 S,\qquad
 A=P[G,a],\quad B=P[G,a,a]
\]
for a polynomial $S$. The readings are determined by $H_2$
and
\begin{equation}\label{eq:asymmetry}
       -\tfrac12(P-H_2)''(a)=\lambda w A+(1+\lambda)w^2 B .
\end{equation}
Newton's formula bounds the coefficient norm of $H_2$ by
$C D_2^3(P;G)$. Also $|A|\le D_3^3(P;G)$ and
$|B|\le D_4^3(P;G)$, while $w|B|\le 2D_3^3(P;G)$ by
the recursion at the extremes.

If $\lambda=0$, $H_2+B u W$ gives \eqref{eq:order} at
$k=4$. For $P=u W$ every polynomial with the same readings
must have $B=1$, so its coefficient norm is bounded below
by a positive absolute constant by the fourth derivative
estimate. Yet $D_3^3(P;G)\lesssim w$ by scaling, and $w$
is smaller than every fixed power of $d_G$. Order three
therefore fails.

If $\lambda=a$, the polynomial
\[
        H_2+\big(A+(1+\lambda)w B/\lambda\big)W
\]
has the required readings, proving \eqref{eq:order} at
order three with a loss $O(1/a)$. For $P=W$ one has
$D_2^3(P;G)\lesssim w$, whereas any representative in
$\mathcal H_G$ satisfies $A+(1+\lambda)w B/\lambda=1$.
Both coefficients $A,B$ are bounded by a constant times
its coefficient norm, and $w/\lambda\to0$. Thus order two
fails.

Finally, move each rightmost site by $a w$ using a smooth
bump equal to one at that site and supported within $w/4$
of it, leaving all other sites fixed. The displacements have
derivatives bounded by $O(a)$ and disjoint supports, giving
a $C^1$ perturbation of the identity with derivative between
$1/2$ and $3/2$ if the first index is large. The comparison
uses the same specified orders, without transporting the
differential operators by a chain rule.
\end{proof}

\section{Different closed sets for different derivatives}\label{sec:labels}

\subsection{The original formulation}
Let $T=[-2,2]$ or $\R$, and let $F_m\subset T$ be closed
for $m=0,1,\ldots$. Mityagin \cite[p.~124, Problem~5]{Mit}
asks for a condition on this sequence for
\begin{equation}\label{eq:labelkernel}
     I_F=\{f\in C^\infty(T): f^{(m)}(x)=0
                       \text{ for }x\in F_m,\ m\ge0\}
\end{equation}
to be topologically complemented. If all $F_m$ coincide, the
previous results give a local distance criterion. For the interval
this follows also by restriction and extension from the interval
itself. With general labels a value constraint at $x$ need not
accompany a derivative constraint there.

We give a test involving integers and finite matrices of the
labelled points. On the interval the entries use only rational
operations on the points and the integer parameters. There
are quantifiers over integer sequences. In particular we do
not assert a uniform bound on the highest derivative label
that must be inspected. The distinction is visible already
for $F_m\subset\{0\}$. Any finite list gives a complemented
kernel, whereas taking every label at zero does not.

\subsection{Fixed coordinates and rows}
Let $\seq$ be the real space of rapidly decreasing sequences
with seminorms $\sup_{\nu\ge0}(1+\nu)^p|x_\nu|$.
Use $E=\seq$ on the interval and the countable product
$E=\prod_{b\ge1}\seq$ on the line. Number the blocks starting
at one, using the single block $b=1$ in the interval case.
Fix an enumeration $j=1,2,\ldots$ of coordinate pairs
$(b(j),\nu(j))$ with $\nu(j)\ge0$, and write
$\langle j\rangle=1+\nu(j)$.

Use the following synthesis functions $e_j$.
\begin{enumerate}
\item For $T=[-2,2]$ take $e_j(x)=T_{\nu(j)}(x/2)$.
\item For $T=\R$ enumerate the integers as $c_b$.
Choose once a smooth partition of unity $\chi_b$ supported
inside $(c_b-2,c_b+2)$, for example by normalizing integer
translates of a fixed bump supported in $[-3/2,3/2]$ and
positive in its interior. In block $b=b(j)$ take
\[
                e_j(x)=\chi_b(x)T_{\nu(j)}((x-c_b)/2).
\]
\end{enumerate}
Then $Sx=\sum_jx_j e_j$ is a continuous linear surjection
$E\to C^\infty(T)$ admitting a continuous linear section $R$.
On the interval, expand $f(2\cos\theta)$ into its cosine series.
Repeated integration by parts gives rapid decay continuously in
$f$, and \eqref{eq:interval} applied repeatedly gives convergence
in every derivative on the closed interval. This also verifies
the identity at endpoints. On the line use these coefficients on
each translated interval before multiplication by $\chi_b$.
Local finiteness gives the two assertions. In particular, with
$I=S^{-1}I_F$, the splitting
$E=\ker S\oplus R(C^\infty(T))$ identifies
$I=\ker S\oplus R(I_F)$. A projection onto $I_F$ gives a
projection onto $I$, and conversely one onto $I$ can be
composed with $R$ and $S$ to give one onto $I_F$.

Choose a countable dense subset of each nonempty $F_m$, and
enumerate the resulting distinct pairs $\sigma=(x_\sigma,m_\sigma)$.
Write $\Gamma_r$ for the first $r$ pairs, or all pairs if
there are fewer. Use
\begin{equation}\label{eq:entries}
            a_{\sigma j}=e_j^{(m_\sigma)}(x_\sigma),\qquad
            A_{r,K}=(a_{\sigma j})_{\sigma\in\Gamma_r,\ j\in K}.
\end{equation}
The full row is denoted by $a_\sigma$ and the column restricted
to $\Gamma_r$ by $a_{r,j}$. Then $I=\bigcap_\sigma\ker a_\sigma$
by continuity. We use bounds
\begin{equation}\label{eq:D}
        |a_{\sigma j}|\le D_{\sigma,b(j)}
                          \langle j\rangle^{2m_\sigma}
\end{equation}
with finite block support for each row. Take $D_{\sigma,1}=1$
on the interval, by \eqref{eq:interval} on an interval of
length four. On the line one may take
$\sum_{i=0}^{m_\sigma}\binom{m_\sigma}{i}
       |\chi_b^{(i)}(x_\sigma)|$
for $|x_\sigma-c_b|\le2$ and zero otherwise.

\subsection{Integer parameters}
A \emph{table} consists of integers $R_b\ge1$,
$C_{b,p}\ge1$ and $q_{b,p}\ge0$ for all blocks $b$ and
$p\ge0$. Define
\begin{equation}\label{eq:table}
 B_{jk}=
 \begin{cases}
 \displaystyle\min_{0\le p\le \nu(j)}
       C_{b,p}\langle j\rangle^{-p}\langle k\rangle^{q_{b,p}},
                          & b=b(j),\ b(k)\le R_b,\\[3pt]
 0,                       & b=b(j),\ b(k)> R_b .
 \end{cases}
\end{equation}
On the interval $R_1=1$ suffices. Independently, for testing
the table take a nondecreasing unbounded function
$g:\N_0\to\N_0$ and arbitrary integers $d_b\ge0$. Set
\[
     W_k=2^{-d_{b(k)}}\langle k\rangle^{g(\nu(k))},
        \qquad \alpha_j=2^{-j-\nu(j)},\qquad
     D_{jk}^* = B_{jk}^2+\alpha_j^2 W_k^2 .
\]
Here $D_{jk}^*$ denotes a scalar weight, distinct from the
row constants in \eqref{eq:D}.

For $r\ge1$ let $\mathcal B_r$ be the union of the indicated
block supports for $\sigma\in\Gamma_r$. Take the least
nonnegative integer $L$ satisfying, with $h_r=\max_{1\le j\le r}(j+\nu(j))$,
\begin{equation}\label{eq:L}
   g(L)\ge 1+\max_{\sigma\in\Gamma_r}2m_\sigma,\qquad
   L\ge r4^{h_r}\sum_{\sigma\in\Gamma_r,\ b\in\mathcal B_r}
                          D_{\sigma b}^2\,4^{d_b}.
\end{equation}
Use zero for an empty maximum. For each $1\le j\le r$ put
\begin{equation}\label{eq:gramlab}
 G_{j,r}=\frac1r I_{\Gamma_r}+
       \sum_{\substack{b(k)\in\mathcal B_r\\\nu(k)\le L}}
              \frac{a_{r,k}a_{r,k}^*}{D_{jk}^*}.
\end{equation}
The identity term makes inversion unconditional. In particular
the test never calls for an inverse of an infinite matrix.

\begin{theorem}[Labelled-point test]\label{thm:label}
The space \eqref{eq:labelkernel} is complemented if and only if
there exists a table \eqref{eq:table} such that for every
$g,(d_b)$ as above and every $n\ge1$, some $r\ge n$ satisfies
the following finite matrix inequality. Put $K=\{1,\ldots,n\}$
and $y=\vv A_{n,K}$, stacking successive rows as columns in
one vector indexed by $(\sigma,k)$. Then
\begin{equation}\label{eq:lab}
 \boxed{\displaystyle
  \sum_{j=1}^r a_{n,j}a_{n,j}^*
     \otimes\left(A_{r,K}^*G_{j,r}^{-1} A_{r,K}\right)
                     \ \succeq\  y y^* .}
\end{equation}
Here $\otimes$ is the Kronecker product and $\succeq$ is the
positive semidefinite order. If there are no rows the condition
is vacuous. The answer is independent of the dense subsets
and the enumerations.
\end{theorem}

Only one table is allowed, chosen before the two sequences of
test parameters. One reason for including the $W_k$ is that
the common kernel of all the rows need not behave like a
kernel defined by finitely many rows in a fixed Hilbert norm.
The extra weights make all rows continuous simultaneously.
We will remove them only after testing.

\section{One simultaneous operator from a quadratic inequality}\label{sec:dual}

The argument below uses only the row bounds and the topology of
$E$. Write $e_k^{\rm seq}$ for a coordinate vector in $E$.
For a table define the diagonal map
$B_j f=(B_{jk}f_k)_k$ from $E$ to $\ell^2$.
This is continuous since only finitely many blocks occur for
each $j$, with polynomial growth in the input frequency.

\begin{lemma}[Operator bounds]\label{lem:table}
Every continuous linear $P:E\to E$ admits a table and a
matrix $H$ with
\begin{equation}\label{eq:H}
               P_{jk}=H_{jk}B_{jk},\qquad
               \sum_{j,k}|H_{jk}|^2\le 1/4 .
\end{equation}
Conversely, any table and any square summable $H$ define a
continuous linear map by this formula.
\end{lemma}

\begin{proof}
For an output block $b$, continuity into its order-zero norm
shows that the entire block vanishes on inputs zero on some
finite initial set of blocks, say through $R_b$. For each
$p\ge0$ continuity into order $p$ then gives a bound
\[
      |P_{jk}|\le C'_{b,p}\langle j\rangle^{-p}
                                \langle k\rangle^{q'_{b,p}}
                      \quad(b(j)=b,\ b(k)\le R_b)
\]
by testing coordinate vectors. Apply these bounds to
$2^b R_b\langle j\rangle\langle k\rangle |P_{jk}|$,
using order $p+1$ and increasing the input exponent by one.
Take integer upper bounds on the constants and then the
minimum in \eqref{eq:table}. With $H_{jk}=P_{jk}/B_{jk}$
where the denominator is positive, and zero elsewhere,
the squares sum to at most a constant times
$\sum_b4^{-b}/R_b$, by summing the two inverse squares of
frequencies in each pair of blocks. Multiply all constants in
the table by one sufficiently large integer to get
\eqref{eq:H}.

Conversely for fixed $b,p$, the bound by the $p$th term of
the minimum holds whenever $\nu(j)\ge p$. For the finitely
many other $j$ in this block use the zeroth term, increasing
the constant and the input exponent. Thus
$\langle j\rangle^p\|B_j f\|_2$ is bounded uniformly on the
block by a constant times one continuous seminorm of $f$.
The formula $(Pf)_j=\langle H_j,B_jf\rangle$ now proves
continuity.
\end{proof}

Use a real matrix $\Lambda=(\lambda_{\sigma k})$ with finite
support on rows and coordinates. For each $j$ let $w_j$ be
the finite sequence
\[
          (w_j)_k=\sum_\sigma \lambda_{\sigma k}a_{\sigma j}.
\]
Define
\begin{align}
    D(\Lambda)&=\sum_j\inf_{f\in I}\|B_j(w_j-f)\|_2^2,
       &p(\Lambda)&=\sum_{\sigma,k}\lambda_{\sigma k}a_{\sigma k}.
       \label{eq:distlab}
\end{align}
The sum defining $D$ is finite in value. Indeed $w_j$ has
polynomial growth in the output frequency on finitely many
blocks, and $B_{jk}$ decays faster than any power there for
each of the finitely many relevant $k$.

\begin{proposition}\label{prop:dual}
If $I$ is complemented, some table gives
$4|p(\Lambda)|^2\le D(\Lambda)$ for all $\Lambda$.
Conversely $|p(\Lambda)|^2\le D(\Lambda)$ for all $\Lambda$
with a single table suffices for complementability.
\end{proposition}

\begin{proof}
In the first case take the projection $P$ with kernel $I$
so that $a_\sigma P=a_\sigma$. Write it in form
\eqref{eq:H}. Every $H_j$ is orthogonal to $B_j I$.
Expansion on coordinate vectors gives
\begin{equation}\label{eq:pairing}
             p(\Lambda)=\sum_j\langle H_j,B_j w_j\rangle.
\end{equation}
Project each $B_j w_j$ orthogonally onto
$V_j=(B_j I)^\perp$. The squared norm of the resulting
vector in $\bigoplus_j V_j$ is exactly $D(\Lambda)$,
so Cauchy--Schwarz gives the bound.

Conversely, the weaker bound makes the rule sending this
vector to $p(\Lambda)$ a well-defined linear functional of
norm at most one on the subspace of all these vectors.
Extend by continuity to its closure and use Hilbert space
duality. There is a single $H\in\bigoplus_jV_j$ of norm
at most one giving \eqref{eq:pairing} for every $\Lambda$.
Lemma~\ref{lem:table} constructs $P$. Orthogonality says
$P|_I=0$, and testing a single entry of $\Lambda$ gives
$a_\sigma P e_k^{\rm seq}=a_{\sigma k}$. Finite sequences
are dense in $E$, so $a_\sigma P=a_\sigma$. Thus
$f-Pf\in I$ for every $f$, $P^2=P$ and $\ker P=I$.
\end{proof}

\section{Eliminating the common kernel from the test}\label{sec:labelproof}

\subsection{Fast weights and the order of quantifiers}
For a fixed choice of $g,(d_b)$ use the Hilbert norms
\[
 \|f\|_{j,W}^2=\|B_j f\|_2^2+\alpha_j^2\sum_k W_k^2 |f_k|^2.
\]
Write $H_{j,W}$ for the weighted sequence space of finite norm.
It embeds continuously in $E$, since on each fixed block $W_k$
eventually exceeds any power of $\langle k\rangle$.
In particular every $a_\sigma$ is continuous there. Put
\[
       D_W(\Lambda)=\sum_j
          \inf_{f\in I\cap H_{j,W}}\|w_j-f\|_{j,W}^2 .
\]
This is finite in value by taking $f=0$. For the extra term
use $\alpha_j=2^{-j-\nu(j)}$ and polynomial growth of the entries
of $w_j$. The frequency in this factor allows any enumeration.

\begin{lemma}\label{lem:inf}
For each finite $\Lambda$ one has
$D(\Lambda)=\inf_{g,(d_b)}D_W(\Lambda)$.
\end{lemma}
\begin{proof}
The inequality $D\le D_W$ is immediate. For the reverse, take
$f_j\in I$, zero except for finitely many $j$, such that
$\sum_j\|B_j(w_j-f_j)\|_2^2<D(\Lambda)+\eps$.
This is possible by first controlling the tail with $f_j=0$,
as in \eqref{eq:distlab}.

For these finitely many nonzero sequences, choose $g$ increasing
to infinity slowly enough that on every block $b$,
\[
     \sum_{k:\,b(k)=b}
        \langle k\rangle^{2g(\nu(k))}|(f_j)_k|^2<\infty .
\]
For instance choose strictly increasing cutoffs $N_p$ such
that in blocks $b\le p$ the tails from frequency $N_p$ on,
with exponent $2p$, are at most $2^{-p}$ for each chosen
sequence. Use $g=p$ on $[N_p,N_{p+1})$, with $g=0$ before
the first cutoff. Choose $d_b$ large enough to make the
corresponding sums after multiplication by $4^{-d_b}$ at most
$2^{-b}$ in block $b$. Then all $f_j$ belong to their
$H_{j,W}$. The sum
$\sum_{j,k}\alpha_j^2 W_k^2 |(w_j-f_j)_k|^2$ is finite.
Increasing all $d_b$ by a common integer brings it below
$\eps$. This proves the claim.
\end{proof}

\subsection{Finite Gram matrices}
Fix $W$ and $n$, with $\Lambda$ supported on
$\Gamma_n\times K$, $K=\{1,\ldots,n\}$. For $r\ge n$ define
\[
        G^\infty_{j,r}
           =\sum_{k\ge1}\frac{a_{r,k}a_{r,k}^*}{D_{jk}^*},
       \qquad
        y_{j,r}= A_{r,K}(w_j|_K).
\]
This infinite series is used only in the proof. It is the
finite Gram matrix of the Riesz representatives of the
first rows on $H_{j,W}$. For $j\le r$,
\begin{equation}\label{eq:gramorder}
     G^\infty_{j,r}\preceq G_{j,r}
         \preceq G^\infty_{j,r}+r^{-1}I .
\end{equation}
Indeed the discarded positive tail has trace at most
\[
  4^{h_r}\sum_{\sigma\in\Gamma_r,\ b\in\mathcal B_r}
       D_{\sigma b}^2\,4^{d_b}\sum_{\nu>L}(1+\nu)^{-2}
       \le 1/r
\]
by \eqref{eq:D} and \eqref{eq:L}. This proves both inequalities.

For a positive definite matrix $G$ the identity
\begin{equation}\label{eq:variational}
       y^* G^{-1}y=\max_z(2z^*y-z^*Gz)
\end{equation}
follows by completing the square. For $G^\infty_{j,r}$ the
supremum on the right, with $y=y_{j,r}$, is the squared
norm of the projection of $w_j$ onto the span of these
Riesz representatives. Indeed the variable $z$ gives the
coefficients of the linear combination being subtracted
from $w_j$. This reasoning also works for dependent rows.
Increasing $r$ makes these spans dense in the orthogonal
complement of $I\cap H_{j,W}$.

Let $Q_r(\Lambda)$ be the quadratic form on the left of
\eqref{eq:lab}. By the definition of the Kronecker product,
\[
       Q_r(\Lambda)=\sum_{j=1}^r y_{j,r}^*G_{j,r}^{-1} y_{j,r}.
\]
Define $Q_r^-$ by replacing $G_{j,r}$ here by
$G^\infty_{j,r}+r^{-1}I$. The variational formula gives
\begin{equation}\label{eq:sandwich}
       Q_r^-(\Lambda)\le Q_r(\Lambda)\le D_W(\Lambda),
       \qquad Q_r^-(\Lambda)\uparrow D_W(\Lambda).
\end{equation}
For monotonicity, extend a trial vector $z$ by zeros. Its
penalty $\|z\|^2/r$ decreases and the other terms in
\eqref{eq:variational} stay fixed. For convergence, first use
finitely many $j$ and finite linear combinations for each,
and then let $r$ increase to remove their penalties. Their
supremum gives the full sum of squared distances.

\begin{proof}[Proof of Theorem~\ref{thm:label}]
If $I$ is complemented, use the table in
Proposition~\ref{prop:dual}, so that $D_W\ge4|p|^2$.
The increasing convergence in \eqref{eq:sandwich} is uniform
as convergence of quadratic forms on the unit sphere of the
finite demand space, by polarization. On the orthogonal
complement of $\ker D_W$ the minimum of $D_W$ on that sphere
is positive, unless the complement is zero. On the kernel
all the forms vanish, with no cross terms by positivity.
Consequently for some single $r$, $Q_r^-\ge D_W/2$ on the
entire space. This proves \eqref{eq:lab}.

Conversely, for each finite $\Lambda$ choose $n$ containing
its support. For every $W$ the test and \eqref{eq:sandwich}
give $|p(\Lambda)|^2\le D_W(\Lambda)$. Take the infimum by
Lemma~\ref{lem:inf} and apply Proposition~\ref{prop:dual}.
The coordinate splitting in Section~\ref{sec:labels} completes
the proof. The equivalence with \eqref{eq:labelkernel} proves
independence of the choices.
\end{proof}

\subsection{Differential constraints in charts}
The same test works on a second countable smooth manifold for
a countable collection of smooth linear differential operators,
each required to vanish on a given closed set. To spell out
the reduction, take a countable locally finite system of
relatively compact coordinate cubes and a subordinate smooth
partition with supports inside those cubes. Rescale to closed
cubes $[-2,2]^d$ contained in larger charts. Use products of
the Chebyshev polynomials within each block, listing the
multi-indices in order of total degree. The degree of the
polynomial at position $\nu$ is at most $\nu$.
Restriction to the cubes followed by cosine expansions in all
variables gives a continuous section. Rapid decay in the block
index of frequency follows by integrating by parts in a
coordinate of maximal frequency, since the number of terms up
to total degree $l$ is polynomial in $l$. Conversely rapid
decay gives convergence in all derivatives by the interval
estimate in each coordinate. Multiplication by the partition
and summation give the split synthesis map. A row of order
$m$ has \eqref{eq:D} by the product rule in the finitely
many charts meeting the point, with constants obtained from
the operator and the partition at that point. All arguments
after \eqref{eq:D} apply without change. This formulation
specifies the operators as part of the data, since isolated
higher derivatives by themselves need not be invariant under
a change of chart.

\subsection{A direct test for discrete derivative labels}
There is a simple answer when every individual label set is
locally finite. Accumulation across orders is the entire
obstruction.

\begin{proposition}\label{prop:discrete}
Suppose each $F_m$ is locally finite in $T$. Then
\eqref{eq:labelkernel} is complemented if and only if for
each compact interval $J\subset T$ one has
\[
                        \sum_{m\ge0}\#(J\cap F_m)<\infty .
\]
\end{proposition}
\begin{proof}
The map $f\mapsto (f^{(m)}(x))_{m\ge0,\,x\in F_m}$ is onto
the full product of lines. To see this, correct order $m$
after all lower orders. Around the points $x\in F_m$ use
pairwise disjoint locally finite neighborhoods containing
no other point of $\bigcup_{i\le m}F_i$. Add a multiple of
$(t-x)^m/m!$ times a rescaled cutoff equal to one near $x$.
By decreasing its radius after the coefficient is fixed we
can make the norm through order $m-1$ at most $2^{-m}$
for $m\ge1$. The power $m$ preserves every lower order at
the same point. Summing first over the sites and then over
orders gives a smooth function with the required data, also
at interval endpoints.

By the open mapping theorem this identifies the quotient
with the product topologically. A continuous linear section,
followed by restriction in the supremum norm to any compact
interval, can depend on only finitely many coordinates.
On a slightly smaller interval, all its derivatives then
depend on these same coordinates, including one-sided
derivatives at endpoints of $T$. This proves necessity by
enlarging the original compact interval relatively in $T$.
Under the stated bound only finitely many entries occur
at any site and the union of sites is locally finite.
Disjoint local Taylor polynomials with cutoffs give a
continuous linear section.
\end{proof}

\section*{Formal companion}
\addcontentsline{toc}{section}{Formal companion}
\noindent\href{https://github.com/AxelHu/lean-formalizations/tree/9e05bfa8ef8d61709523047bea3ffacd8e6ad04e/finite-whitney}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/9e05bfa8ef8d61709523047bea3ffacd8e6ad04e/finite-whitney/Routes.lean}{Formal statements}\par
The companion Lean files use the namespace \texttt{FiniteWhitney}.
They verify selected parts of the proofs. The following are
entry points.
\begin{itemize}
\item \texttt{FWDistances} and \texttt{FWCertificate} prove the
determinant estimates and the selection of a bounded number of
rows from the polynomial bounds in Section~\ref{sec:matrix}.
\item \texttt{FWChain} derives the distance products and the
one-dimensional Markov estimate from the polynomial reading
hypothesis. \texttt{FWPower} gives the scale iteration for
the comparison inequalities. \texttt{FWAmplify} proves the
uniform amplification estimate with the constant $32$.
\item \texttt{FWDivided} and \texttt{FWTrim} give the polynomial
identities and the binomial bound in Lemma~\ref{lem:trim}.
\texttt{FWSwing} proves Lemma~\ref{lem:swing}.
\texttt{FWProbe} verifies the two product estimates on
the same polynomial for the low and high lists.
\texttt{FWLastGap} gives the finite argument from the gap
bounds to a uniform exponent in Theorem~\ref{thm:skips}.
\item \texttt{FWPairing}, \texttt{FWUniform},
\texttt{FWVariational} and \texttt{FWLabels} treat simultaneous
Hilbert space realization, uniform truncation on a finite
demand space, the inverse variational identity and the finite
matrix inequality with the stated ordering of pairs.
\end{itemize}
The passages to and from the smooth function spaces, the
plurisubharmonic comparison itself, the constructions of sets,
and the infinite weighted approximation in the labelled test
are among the arguments given in the text. The files do not
constitute formal proofs of all the extension theorems.

\phantomsection\end{document}